\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=5.55in,textheight=8.2in,headheight=16pt,centering]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,booktabs,microtype,xcolor}
\definecolor{ink}{RGB}{15,69,88}
\usepackage[colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,pdfauthor={David Ganz},pdftitle={Lyapunov stability of homogeneous quadratic fields with rectifiable trajectories}]{hyperref}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{main}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{ex}[thm]{Example}
\newtheorem{remark}[thm]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\eps}{\varepsilon}
\newcommand{\amp}{\mathcal A}
\newcommand{\length}{\mathcal L}
\newcommand{\fin}{\mathsf{FIN}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\var}{\operatorname{Var}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{\vspace{-1.4em}\bfseries Lyapunov stability of homogeneous\\ quadratic fields with\\ rectifiable trajectories}
\author{David Ganz}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
For two fixed homogeneous quadratic integer vector fields $P,Q$ the set of natural numbers $a$ for which the origin of $\dot x=P(x)+aQ(x)$ is Lyapunov stable is $\Sigma^0_2$-complete. Every trajectory is complete and has finite length on the whole time axis. Every nonconstant trajectory joins two distinct equilibria, and the equilibrium set is independent of $a$. A second pencil preserves Euclidean norm exactly and has the same complexity for uniform boundedness of length on the unit sphere.

We obtain two-sided estimates, uniform in the input, for maximal amplification and total length. Up to fixed multiplicative constants a single pencil realizes every lower semicomputable profile with values in $[1,\infty]$ by computable substitution in its parameter. On real parameter intervals the possible stability loci are precisely unions of uniformly effectively closed sequences. Deciding stability at every point of a rational interval is $\Pi^1_1$-complete, even under the promise of stability at every rational parameter. The proof uses a frequency test for integer ratios and a quadratic lift that controls both ambient perturbations and time reversal.
\end{abstract}
\clearpage
\tableofcontents
\clearpage

\section{The degree-two question}\label{sec:intro}

A particle starts near the equilibrium at the origin. It moves along a curve of finite length and comes to rest, possibly at a different equilibrium. Suppose this happens for every initial condition, even if the direction of time is reversed. Is there an algorithm to decide whether all sufficiently small starts stay in the unit ball? We prove undecidability with the vector field specified by a list of integers multiplying monomials of degree two.

The algorithmic stability problem goes back to Arnold \cite{arnold,problems}. Korda \cite{korda} proved undecidability for Lyapunov stability of homogeneous polynomial fields of a fixed odd degree. Shevchenko, Liu and Liu \cite{sll} gave a reduction to cubics and proved a completeness theorem for global asymptotic stability in odd degrees. They explicitly ask in \cite[\S11.3]{sll} whether Lyapunov stability is decidable in degree two. The parity obstruction motivating the question is visible in a single identity. For a homogeneous quadratic field $F$,
\[
                 F(-x)=F(x).
\]
If $x$ solves the equation on an interval $I$, then $t\mapsto -x(-t)$ solves it on $-I$. Thus a construction attracting nearby trajectories to a model on one side of a sphere produces a repelling model on the other side. A reduction for Lyapunov stability must bound the excursions of \emph{all} sufficiently small starts, including those near the repelling model.

\subsection{Statements}

All spaces carry their Euclidean norms, written $|\cdot|$. Time is real. Stability means forward Lyapunov stability, with existence on the whole forward half-line required for all starts in the indicated neighborhood. Write $\Phi^F_t$ for the solution map. For a complete homogeneous field of positive degree put
\begin{align}
 \amp(F)&=\sup_{|z|=1,\ t\ge0}|\Phi^F_t(z)|,\label{eq:A}\\
 \length(F)&=\sup_{|z|=1}\int_{\R}|F(\Phi^F_t(z))|\,dt .\label{eq:L}
\end{align}
The second supremum may be infinite even when every integral is finite. Arc length counts motion with multiplicity. A field is complete when its maximal solutions are defined on $\R$.

Use $\N=\{0,1,\ldots\}$ and let $W_a$ be a standard enumeration of the computably enumerable subsets of $\N$. Write
\[
        H(a)=1+\sup\big(\{0\}\cup\{n^2:n\in W_a\}\big).
\]
Comparability $f\asymp g$ means that $c g\le f\le C g$ for two constants $0<c\le C<\infty$ for the fixed construction, with the inequalities understood on the extended nonnegative line.

\begin{main}[A quadratic pencil]\label{main:A}
There are fixed homogeneous quadratic integer fields $P,Q$ on one finite-dimensional real space such that $F_a=P+aQ$ has the following properties for every $a\in\N$.
\begin{enumerate}
\item Every orbit is complete and has finite length on $\R$. Every nonconstant orbit has two distinct equilibrium limits. The set of equilibria does not depend on $a$.
\item There is a common conserved positive semidefinite quadratic form of corank one. In suitable orthonormal coordinates the form is the sum of squares of all coordinates except the last.
\item Uniformly in $a$,
\[
                \amp(F_a)\asymp 1+\length(F_a)\asymp H(a).
\]
\end{enumerate}
Consequently the stability set of the origin is exactly $\fin=\{a:W_a\text{ is finite}\}$, a $\Sigma^0_2$-complete set under computable many-one reductions.
\end{main}

\begin{main}[Conserved norm]\label{main:B}
There are fixed homogeneous quadratic integer fields $P_*,Q_*$ in a fixed dimension for which $F^*_a=P_*+aQ_*$ satisfies part 1 of Theorem~\ref{main:A},
\[
 z\cdot F^*_a(z)=0,\qquad 1+\length(F^*_a)\asymp H(a).
\]
In particular even for this family with $\amp=1$ the existence of a common finite length bound over unit starts is $\Sigma^0_2$-complete.
\end{main}

In both statements the comparison for length remains valid for the supremum of forward lengths. The second theorem moves the observable motion to a circle. Tracking the angle as a real coordinate would change the metric question, so the proof estimates the length of the circle trajectory directly.

\begin{main}[Degree and size]\label{main:C}
For some $N$ and every $n\ge N$, deciding stability at zero for homogeneous rational fields in dimension $n$ is $\Sigma^0_2$-complete at each fixed degree $d\ge2$. Degree one is decidable. Moreover, given any lower semicomputable function $g\colon\N\to[1,\infty]$ by an increasing rational approximation, one can computably choose indices $a(i)$ for which
\[
      \amp(F_{a(i)})\asymp 1+\length(F^*_{a(i)})\asymp g(i)
\]
with comparison constants independent of the function and of $i$.
\end{main}

Theorem~\ref{main:D} in Section~\ref{sec:loci} gives the real parameter version. Theorem~\ref{thm:interval} classifies five interval problems, including stability for every parameter without a common stability radius.

The dimension in the construction is large. In particular nothing here decides the three-dimensional homogeneous problem. The equilibrium sets in Theorems~\ref{main:A} and~\ref{main:B} have nonzero points. Convergence of individual solutions in these results is different from global asymptotic stability of zero.

\subsection{Relation to earlier work}

The distinction between the real parameter geometry of stability and its algorithmic behavior at rational parameters matters here. A nonsemialgebraic set of coefficients can still have a decidable rational trace. Conversely, knowing a polynomial formula for the velocities gives very little direct information about uniform bounds at infinite time. For background on algorithmic questions in systems theory see Blondel and Tsitsiklis \cite{bt}. The complexity of homogeneous cubic asymptotic stability was investigated by Ahmadi \cite{ahmadi}. Polynomial and rational Lyapunov functions are central to algebraic approaches to stability \cite{ae}. The stability notion here permits nonzero equilibria arbitrarily close to zero, so that strict decrease away from zero would be an inappropriate requirement.

Lu \cite[Theorem 1.1]{lu} obtains $\Sigma^0_2$-completeness in dimension four at fixed odd degrees at least $143$, with convergence of forward orbits. The conclusion concerning fixed dimension in the present work has a different emphasis. We give up a small dimension to obtain the least possible nonlinear degree, quantitative control of amplification and rectifiability on \emph{both} time half-lines. We do not use the proofs of \cite{korda,lu,sll} as black boxes.

Computations can be represented by finite-dimensional ordinary differential equations in several senses. Examples include robust simulations of Turing machines \cite{graca} and characterizations of polynomial time in terms of the length of solution curves \cite{bcp}. Our integer variables enter through frequency ratios. We never need to identify a simulation step inside the flow. The number of arithmetic witnesses and the size of their coordinates may affect the time needed for an excursion. Neither enters the final upper bound except through the single output integer that they certify.

The issue of extending dynamics from an invariant set has a long history. The invariant manifolds of \cite{fenichel,hps} and the trajectory comparison methods of \cite{palmer} provide useful perspectives. Quadratic embeddings with energy constraints occur, for example, in work of Tao \cite{tao} and Torres de Lizaur \cite{torres}. Here a quantitative extension to arbitrary starts is needed even where the direction of the simulated vector ceases to be defined. We prove the required estimates directly.

\subsection{How to read the proof}

There are three logically separate constructions.
\begin{enumerate}
\item A skew polynomial field on a sphere carries a nonnegative observation. Its integral can be large only near integer resonance. Exact resonances give integrals proportional to squares of enumerated outputs, however small the Fourier coefficients that detect the resonances may be.
\item A second sphere allows only finite intervals of that motion. An interval of very long duration is run at small spatial scale. Its cost in length stays bounded, while the observation records the full signal. This construction has two versions depending on whether the signal should drive a translation or a rotation.
\item A quadratic lift preserves the observations on an invariant copy. The proof away from the copy has two parts. We compare the direction to an actual sphere trajectory by moving terminal data backwards. We then prove an estimate of bounded variation for the remaining coordinates by splitting a scalar differential inequality at a single entry time.
\end{enumerate}
The last part is independent of the arithmetic. We state a transfer result for general skew polynomial data, including observations of changing sign. Signs matter because reversing the auxiliary clock will reverse the sign of the translation.

\section{Amplification, length and decision problems}\label{sec:upper}

\subsection{Homogeneity}

Let $F$ be locally Lipschitz on $\R^n$ and positively homogeneous of degree $d\ge1$. We assume $F(0)=0$. We use local existence, uniqueness, the continuation criterion and continuous dependence in their usual finite-dimensional forms \cite{cl,teschl}. Write $I(z)$ for the maximal interval containing zero. For $r>0$,
\begin{equation}\label{eq:scaling}
 \Phi_t^F(rz)=r\Phi_{r^{d-1}t}^F(z),
 \qquad I(rz)=r^{1-d} I(z).
\end{equation}
Differentiation gives the equation and uniqueness identifies the solutions. Rescaling by $1/r$ gives equality for the domains. Consequently a length on any time interval scales by $r$ when the endpoints are transformed accordingly.

\begin{lem}\label{lem:gain}
Stability at zero is equivalent to forward completeness and a common finite bound on the norms of all forward trajectories starting on the unit sphere. A bound $M$ implies
\[
                 |\Phi_t^F(z)|\le M|z| \qquad(t\ge0).
\]
For a complete field the supremum of radii of open balls of starts staying in the open unit ball is $1/\amp(F)$, with $1/\infty=0$.
\end{lem}
\begin{proof}
If the stability condition holds at tolerance one, take any radius $r$ strictly between zero and the supplied start radius. Apply \eqref{eq:scaling} at every unit vector. This gives forward completeness on the unit sphere and a bound $1/r$ there, hence forward completeness everywhere. Conversely the estimate with $M$ follows immediately by scaling and supplies the start radius $\eps/M$ at tolerance $\eps$.

Every radius smaller than $1/\amp(F)$ works. For a larger radius choose an intermediate positive $r$ with $1/r<\amp(F)$. Some unit start exceeds $1/r$ at finite time. Its $r$-multiple leaves the unit ball. This argument also covers infinite amplification.
\end{proof}

For general fields in the decision problem we take the supremum in \eqref{eq:A} on the maximal forward intervals. An incomplete forward solution leaves every bounded set before its finite endpoint, so finite amplification still implies forward completeness. For length one can likewise integrate over maximal intervals. A solution of finite length has a limit at a finite endpoint by the Cauchy criterion, and local existence there extends the solution. Thus finite entire length implies completeness.

\begin{lem}\label{lem:length}
Write $\length_+$ for the supremum of forward lengths on the unit sphere. Then
\[
         \amp\le 1+\length_+\le 1+\length.
\]
For even-degree homogeneous polynomial fields $\length\le2\length_+$. Every complete finite-length trajectory has equilibrium limits at both ends.
\end{lem}
\begin{proof}
The displacement up to any time is bounded by the corresponding length. In even degree the backward length from $z$ equals the forward length from $-z$. For the last assertion finite tail length gives a limit. A short fixed time shift leaves that limit unchanged and, by continuous dependence, acts on it by the local flow. Thus the limiting point is stationary.
\end{proof}

The inequality in the other direction can fail even with norm conservation. For example, in three coordinates consider the quadratic equations
\[
              \dot x=-zy,\quad \dot y=zx,\quad \dot z=0.
\]
Amplification is one while a solution with $z\ne0$ and $x^2+y^2>0$ has infinite length. In Theorem~\ref{main:B} the stronger pointwise hypothesis of finite length still does not force uniform boundedness.

\subsection{Finite observations}

Recall that a set is computably enumerable if a procedure lists its members, allowing repetitions. A predicate on natural numbers belongs to $\Sigma^0_2$ if it is expressible as $\exists k\,\forall j\, R(a,k,j)$ with $R$ recursive. A many-one reduction is a total computable substitution preserving membership in both directions. Completeness means membership and hardness for every predicate at that level. We use the elementary recursion theory of \cite{rogers,soare}.

\begin{prop}\label{prop:upper}
For rational homogeneous polynomial fields of positive degree, the strict tests
\[
       \amp>q,\qquad \length_+>q,\qquad \length>q
\]
are uniformly computably enumerable for rational $q$. Thus the finiteness tests are in $\Sigma^0_2$.
\end{prop}
\begin{proof}
By scaling we may replace the sphere by the closed unit ball. In a strict witness we may even take a start in the open ball by scaling by a number sufficiently close to one. A strict excess in norm is witnessed at finite time. A strict excess in length is witnessed on a compact subinterval by a polygonal sum. Indeed for a continuously differentiable curve the length is the supremum of the inscribed polygonal lengths, by uniform continuity of the velocity on compact intervals. For a two-sided interval include zero among the partition points if needed.

Each witness survives rational perturbation of the start and the times by continuous dependence on compact subintervals of existence. We describe how to enumerate the resulting strict tests without consulting the maximal time function. For each integer $B>1$ replace the argument of $F$ by its coordinatewise projection onto the cube $[-B,B]^n$. This gives a globally bounded Lipschitz field with computable rational upper bounds $M,L>0$ for speed and Lipschitz constant by coefficient sums. It agrees with $F$ on the cube. The same estimates apply with reversed time.

For clarity, if $\tau$ is a step size, the one-step Euler defect starting on the exact trajectory is at most $LM\tau^2/2$, by integrating the speed bound. Propagating errors by $1+L\tau$ gives on $[0,T]$ a node error bounded by
\[
                \tfrac12 M\tau(e^{LT}-1).
\]
Choose rational upper bounds, include observation times among the nodes and add $M\tau$ to check containment between nodes. A strict interior containment certificate justifies use of the original field. Conversely any true compact witness is strictly inside a sufficiently large cube and passes for sufficiently small step size. Enumerating all rational candidates, bounds and precisions therefore semidecides exactly the desired tests. This is a finite-time argument of computable analysis \cite{weihrauch,pour}. No effective rate of convergence at infinite time is assumed.

Finally finiteness is existence of an integer threshold for which no strict excess is ever reported.
\end{proof}

\subsection{The source of hardness}

Fix an acceptable enumeration of programs and write $W_a$ for the set of numbers printed by program $a$ with no input. The construction can equally be made with an enumerator for any given computably enumerable relation on pairs. We use the following elementary fact to identify the exact level.

\begin{lem}
The set $\fin$ is $\Sigma^0_2$-complete.
\end{lem}
\begin{proof}
A bound on all numbers printed by all stages witnesses membership. Given $\exists k\,\forall j\,R(i,k,j)$, print $n$ when for each $k<n$ a counterexample $j$ with $\neg R(i,k,j)$ has been found. These searches can be dovetailed. If a successful $k$ exists, nothing larger than $k$ is printed. Otherwise every $n$ eventually appears. Inserting $i$ in the program is a computable operation.
\end{proof}

The Davis--Putnam--Robinson--Matiyasevich theorem \cite{dpr,mat,book} gives a fixed polynomial $P$ with integer coefficients, in a fixed finite list of variables, such that
\begin{equation}\label{eq:dprm}
  \{(k_0,k_1): k\in\Z^p,\ P(k)=0\}
       =\{(a,n):a\in\N,\ n\in W_a\}.
\end{equation}
To pass from nonnegative to unrestricted integral witnesses use four squares for each nonnegative variable, including equations for the two displayed coordinates, and sum squares of the equations. We take $p\ge2$ and $d=\deg P\ge1$. In the arithmetic part of the proof $d$ refers only to this degree. Write
\[
             P^h(r,b)=r^d P(b/r)
\]
for its polynomial homogenization. All evaluations at $r=0$ use this polynomial extension.

\section{A sphere with an arithmetic observation}\label{sec:signals}

We first construct a sphere field whose trajectories need not converge. The observable records an integer output by the distance traveled in one coordinate of a pair. The rest of the construction will replace the long rotations without losing their effect on the observable.

\begin{thm}\label{thm:sphere}
For some fixed $N$ and even integer $m\ge2$ there are skew matrices $A_a(v)$, homogeneous of degree $m$ in $v\in\R^N$ with rational coefficients affine in $a$, and a nonnegative form $G(v)$ of degree $m$ independent of $a$, with the following properties. On the unit sphere let
\[
                      v'=A_a(v)v.
\]
The integral of $G$ on every entire trajectory is finite. There is a fixed $C$ for which
\begin{equation}\label{eq:arupper}
             \int_{\R} G(v(\theta))\,d\theta\le C H(a)
\end{equation}
on all such trajectories. For each $n\in W_a$ there is a finite forward segment on which the integral is at least $c_* n^2$ for a fixed $c_*>0$.
\end{thm}

\subsection{Frequencies}

We give rational equations first. All variables, including frozen ones, are coordinates of a single unit vector. Complex notation denotes two real coordinates with the ordinary Euclidean metric. Fix the input $a$. Freeze $r,c\in\R$ and $b\in\R^p$ by zero velocities. A complex oscillator at frequency $\omega$ satisfies $z'=\mathrm i\omega z$ and therefore has constant modulus.

Use a common oscillator $w$ at frequency $rc$ and oscillators $z_j$ at $2b_j c$ for $0\le j<p$. Their real signals are
\begin{equation}\label{eq:signal}
      q_j=\frac{\operatorname{Re} z_j}{2-(\operatorname{Re}w)^2}.
\end{equation}
Add two more oscillators with respective frequencies
\begin{equation}\label{eq:extra}
              (b_0-ar)c,\qquad P^h(r,b)^2 .
\end{equation}
For each of these two use its real part directly as signal. In products over all signals we use $j$ for the entire list. Each signal has absolute value at most one on the unit sphere.

For $cr\ne0$ the frequencies in \eqref{eq:signal} can have a constant Fourier mode in the output exactly when $b_j/r$ is an integer, with appropriate nonzero amplitudes and phases. The issue is that a high harmonic has a very small coefficient. No fixed positive threshold on a measured average would suffice. We use a second time scale on which even an arbitrarily small positive limiting average can drive a bounded coordinate all the way to its limiting value.

\subsection{A clock and finitely many filters}

Use a pair $(x_0,y)$ and put $g=y^2$. Its equations are
\begin{equation}\label{eq:clock}
                x_0'=c y^4,\qquad y'=-c x_0 y^3.
\end{equation}
Each signal has its own pair $(u_j,v_j)$ with
\begin{align}
 u_j'&=g v_j^2(q_j-u_j),&
 v_j'&=-g u_jv_j(q_j-u_j).\label{eq:filter}
\end{align}
The pairs can start anywhere on their circles, including at zeros of $v_j$. Define
\[
             J=\prod_j u_j^2 v_j^2,\qquad L=2d+4.
\]
A final pair $(s,t)$ and the observable have the formulas
\begin{align}
 s'&= c r^{L+2} gJt^2,\qquad
 t'=-c r^{L+2}gJst,\label{eq:out}\\
 G_0&=c^2r^L b_1^2 gJt^2 .\label{eq:obs}
\end{align}
Here $t$ is a coordinate. The independent variable in these formulas is $\theta$. Every pair velocity is perpendicular to that pair. Thus all indicated radii are constant and the vector field is smooth and complete on the sphere. The denominator in \eqref{eq:signal} is at least one there.

If $cr=0$ the observable vanishes. Otherwise $s$ is monotone and on every interval $I$,
\begin{equation}\label{eq:balance}
 \int_I G_0\,d\theta
       = |c|(b_1/r)^2 |\Delta_I s|
       \le 2|c|(b_1/r)^2 .
\end{equation}
This already proves individual finiteness with unrestricted starts. The right side alone cannot give a uniform estimate when $r$ tends to zero.

\begin{lem}[Clock estimates]\label{lem:clock}
On any finite interval with $c\ne0$,
\begin{equation}
       \var(g)\le 2,\qquad \int g^2\,d\theta\le 2/|c|.
\end{equation}
On the forward half-line, if $y(0)\ne0$, then $g\to0$ and $\int_0^\infty g\,d\theta=\infty$.
\end{lem}
\begin{proof}
The first inequality follows from $g=x_0(0)^2+y(0)^2-x_0^2$ and monotonicity of $x_0$. The second follows by integrating \eqref{eq:clock}. Bounded variation gives a limit, which must be zero by square integrability. Nonzero $y$ cannot vanish in finite time by uniqueness. Since
\[
                   (y^{-2})'=2cx_0\le2|c|,
\]
a lower bound for $g$ on the forward half-line is $1/(y(0)^{-2}+2|c|\theta)$. This proves the last assertion.
\end{proof}

\section{Estimates away from exact resonance}\label{sec:detune}

\subsection{Bounded primitives}

For a ratio signal put
\[
            \Delta_j=2|c|\,\dist(b_j,r\Z),
\]
and for a direct signal put $\Delta_j$ equal to the absolute value of its frequency. A zero separation carries no estimate in the next lemma. The other signals may still be used.

\begin{lem}\label{lem:prim}
If $\Delta_j>0$, the signal $q_j$ has a primitive bounded on the real line by $2/\Delta_j$, independently of all amplitudes and initial phases on the sphere.
\end{lem}
\begin{proof}
The direct case is immediate. For the common oscillator write $\operatorname{Re}w=B\cos(rc\theta+\psi)$, $0\le B\le1$. Use the uniformly absolutely convergent expansion
\begin{equation}\label{eq:fourier}
  \frac{1}{2-B^2\cos^2 u}
       =\sum_{l=0}^\infty 2^{-l-1} B^{2l}\cos^{2l}u .
\end{equation}
The exponential expansion of $\cos^{2l}u$ has nonnegative coefficients summing to one and only even harmonics. Hence the absolute sum of the coefficients in the expansion in time, including phase factors, is at most one. Multiplication by $\operatorname{Re}z_j$ shifts these frequencies by $\pm 2b_jc$, keeping the absolute sum at most one. Each resulting frequency has absolute value at least $\Delta_j$. Termwise integration using the primitive $e^{\mathrm i\omega\theta}/(\mathrm i\omega)$ gives a uniformly convergent series with the required bound. The derivative series converges uniformly as well. These elementary Fourier arguments are consistent with the absolute convergence framework of \cite{katznelson}.
\end{proof}

\begin{lem}[One failed signal]\label{lem:one}
Assume $cr\ne0$ and $\Delta_j>0$ for one signal. Then for every finite interval $I$,
\begin{equation}\label{eq:one}
       \int_I gJ\,d\theta\le 1+\frac{C}{|c|\Delta_j}
\end{equation}
with a numerical constant $C$.
\end{lem}
\begin{proof}
Omit the index on this pair. The factors omitted from $J$ have magnitude at most one. Differentiating $u^2/2$ gives
\[
 \int_I gJ\le \int_I gu^2v^2
       \le 1+\left|\int_I guv^2 q\,d\theta\right|.
\]
Use the primitive of Lemma~\ref{lem:prim} in the last integral. The two boundary terms cost at most $4/\Delta_j$. Since $|u'|,|v'|\le2g$, we have $|(uv^2)'|\le6g$. Consequently
\[
 \int_I |(guv^2)'|\le\var_I(g)+6\int_I g^2\le 2+12/|c|.
\]
The result follows by integration by parts and $|c|\le1$.
\end{proof}

\subsection{Rounding with constants independent of the program}

The choice of threshold must allow a polynomial identity to be recovered after division by $r^d$. We also need uniformity in the input $a$, which can be arbitrarily large.

\begin{prop}\label{prop:round}
There is $\eta>0$ depending only on $P$ such that for $cr\ne0$ at least one of the following holds.
\begin{enumerate}
\item Some separation is at least $\eta|c||r|^L$. Then $\int_{\R}G_0\le 1+C/\eta$.
\item An integral vector $k$ satisfies
\[
     k_0=a,\qquad P(k)=0,\qquad
     |b_j-rk_j|\le\eta |r|^L\quad (0\le j<p).
\]
Then $\int_{\R}G_0\le 2(|k_1|+\eta)^2$.
\end{enumerate}
\end{prop}
\begin{proof}
In the first case multiply \eqref{eq:one} by $c^2|r|^L b_1^2$ and use $t^2\le1$. The factor $|c|\Delta_j$ cancels the possible small divisors. Pass from finite intervals to the line by positivity.

Otherwise choose nearest integers to $b_j/r$. The ratio tests give the displayed approximation. The direct tests give
\[
      |b_0-ar|\le\eta |r|^L,\qquad
      |P^h(r,b)|\le\sqrt\eta\,|r|^{d+2}.
\]
Thus $|k_0-a|\le2\eta |r|^{L-1}<1$ for $\eta<1/2$. In particular no factor of $a$ multiplies the rounding error. The parameter is compared to a coordinate before testing the fixed polynomial.

For $\eta\le1$ the vectors $b$ and $rk$ and the segment between them have coordinates of magnitude at most two. Let $C_P$ bound the sum of the absolute first derivatives of $P^h$ in $b$ on this box for $|r|\le1$. Then
\[
 |r|^d |P(k)| \le \sqrt\eta\, |r|^{d+2}
                            +C_P\eta |r|^L.
\]
Choose $\eta$ so that $\sqrt\eta+C_P\eta<1$. Integrality forces $P(k)=0$. The final estimate is \eqref{eq:balance}.
\end{proof}

By \eqref{eq:dprm}, the second case has $k_1\in W_a$. In particular, when $W_a$ is empty only the first case can occur for $cr\ne0$. The constant one in $H$ covers the off-resonant observations even then.

\section{Realizing an arbitrary enumerated output}\label{sec:lower}

Fix $n\in W_a$ and an integer solution $k$ of \eqref{eq:dprm} with first two entries $a,n$. Choose $r>0$ sufficiently small and take $b=rk$. Assign fixed small positive values to $c$ and $t(0)$, with $s(0)=0$. Start the complex oscillators on the positive real axis with fixed positive amplitudes. Start all $u_j$ at zero and take $v_j(0)$ positive, greater than twice the amplitude of the signal oscillator. In this comparison the denominator in \eqref{eq:signal} can only reduce the size. Choose the fixed values simultaneously with total squared norm less than $1/2$. The remaining radius, after including $r,b$, goes into $y(0)>0$ with $x_0(0)=0$.

\begin{lem}\label{lem:mean}
Every signal for these data is periodic with strictly positive time mean, allowing constant signals.
\end{lem}
\begin{proof}
The two direct frequencies vanish. For the ratio signals put $u=rc\theta$. The numerator is a positive multiple of $\cos(2k_j u)$. In \eqref{eq:fourier} the terms with $l\ge|k_j|$ contribute strictly positive coefficients at the required harmonic, since $B>0$ and the binomial coefficients at that harmonic are positive. No term has the opposite sign. This includes the constant coefficient when $k_j=0$. Integration over a common period proves the claim.
\end{proof}

\begin{lem}[Convergence of a filter]\label{lem:meanconv}
For these initial conditions, $u_j(\theta)$ tends to the mean $\bar q_j$ and $v_j^2$ stays bounded below by a positive constant for $\theta\ge0$.
\end{lem}
\begin{proof}
Drop the index. If the amplitude bound is $A$, then the interval $[-A,A]$ is forward invariant for $u$ by the signs in \eqref{eq:filter}. This can also be seen by integrating the linear equation with coefficient $g v^2$ along the actual solution. Thus
\[
               v^2=v(0)^2-u^2\ge v(0)^2-A^2>0 .
\]
Set $\alpha=g v^2$. Lemma~\ref{lem:clock} gives $\int_0^\infty\alpha=\infty$ and $\alpha\to0$. Also
\[
 \int_0^\infty|\alpha'|\le
     \var(g)+4\int_0^\infty g^2<\infty .
\]
The mean-zero periodic function $q-\bar q$ has a bounded primitive for the fixed data. Integration by parts gives convergence of the improper integral of $f=\alpha(q-\bar q)$.

Now $U=u-\bar q$ satisfies $U'=-\alpha U+f$. For $\theta\ge T$,
\[
 U(\theta)=e^{-\int_T^\theta\alpha}U(T)+
   \int_T^\theta e^{-\int_s^\theta\alpha} f(s)\,ds .
\]
The kernel as a function of $s$ is increasing and takes values in $[0,1]$. Integrate by parts against $\int_T^s f$ to bound the last term by $2\sup_{s\ge T}|\int_T^s f|$. First let $\theta\to\infty$ and then let $T\to\infty$. This proves convergence. No lower bound on $\bar q$ uniform in the integral tuple is used.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sphere}]
The preceding lemmas show that $J$ eventually has a positive lower bound for the chosen data. Consequently $\int_0^\infty gJ=\infty$. In \eqref{eq:out} the coordinate $s$ increases to $t(0)$. Indeed, if its limit were smaller, $t^2=t(0)^2-s^2$ would stay bounded below and the derivative of $s$ would have infinite integral. Formula \eqref{eq:balance} gives
\[
           \int_0^\infty G_0\,d\theta=c\,t(0)n^2 .
\]
Taking a sufficiently long finite segment gives the required lower bound with $c_*=c\,t(0)/2$. Proposition~\ref{prop:round} proves the upper bound for the rational field.

To make the data polynomial, multiply the velocities and $G_0$ by the same positive factor
\[
                   (2-(\operatorname{Re}w)^2)^2.
\]
It lies in $[1,4]$ on the sphere. A trajectory in the new time runs the same path with speed multiplied by this factor. The integral of the new observable in new time equals the old integral, on corresponding intervals, and finite intervals remain finite.

Each pair equation has the form of a skew matrix applied to the pair. For \eqref{eq:clock} its off-diagonal entry before clearing is $cy^3$, for \eqref{eq:filter} it is $g v_j(q_j-u_j)$ and for \eqref{eq:out} it is $cr^{L+2}gJt$. All have even parity under simultaneous negation, as do the oscillator frequencies. The cleared observation also has even parity. Choose an even $m\ge2$ at least the largest degree. Multiply each homogeneous part of degree $l$ by
\[
                  (v\cdot v)^{(m-l)/2}
\]
where $v$ now denotes the full vector. This gives homogeneous data of common degree $m$ without changing anything on the sphere. Only one oscillator frequency contains $a$, affinely. All coefficients are rational and $G$ remains nonnegative by homogeneity.
\end{proof}

\subsection{Uniform scaling of the coefficients}

From now on use the normalized data
\begin{equation}\label{eq:normalized}
        \widehat A_a=A_a/(1+a),\qquad \widehat G_a=G/(1+a).
\end{equation}
This time change leaves observation integrals unchanged. In particular the lower constant in Theorem~\ref{thm:sphere} is unchanged even though arbitrarily long running times may now be needed. The normalized coefficients lie on a bounded line segment in a finite-dimensional space. All estimates on bounded sets involving any fixed number of derivatives can thus be made uniform in $a$.

This normalization will be applied \emph{before} adding the next clock. If only the simulated velocities were divided by $1+a$ while the observation rate were left unchanged, the observation integral would acquire an unwanted factor $1+a$. If all velocities were divided only after the next clock had been attached, the cost in length of the simulated motion would lack the required uniform estimate.

\section{A finite clock for a long observation}\label{sec:finite}

We now let the simulated vector move on a sphere of small radius $R$. The new clock permits an amount of simulated time of order $1/R$. The actual length spent simulating it is then bounded by a constant. The integral of the observation, in contrast, is computed at the original scale.

\subsection{The two versions}

Use a vector $y\in\R^N$, write $R=|y|$, and where $R>0$ write $y=Rv$. The earlier coordinates are all internal to $v$. Introduce two frozen real coordinates $b,t$ and a pair $p,z$. The full vector is on a new unit sphere. In the first version the field is
\begin{align}
 \dot y &=btz^2\widehat A_a(y)y,\label{eq:small}\\
 \dot p &=bR^m(R^2+t^2)z^2,\qquad
 \dot z=-bR^m(R^2+t^2)pz .\label{eq:pz}
\end{align}
The signed observation is
\begin{equation}\label{eq:signed}
              S=btz^2\widehat G_a(y).
\end{equation}
In the second version include another pair $u,w$ among the unit sphere coordinates with
\[
                 (\dot u,\dot w)=S(-w,u).
\]
Use zero external observation for this version.

These equations are polynomial at $R=0$ since $m$ is even. All skew entries and the observations have degree $m+4$. Their coefficients are affine rational functions of $a$ with common denominator $1+a$, meaning that the numerators have degree at most one in $a$. In particular the factor $1$ in \eqref{eq:pz} can be written as $(1+a)/(1+a)$. All block norms are preserved.

\begin{prop}\label{prop:finite}
Both sphere fields have the same stationarity test $bRz=0$ in their respective coordinates. At such points the observation vanishes. Every other orbit has strictly monotone $p$. All trajectories have finite length on $\R$, and the absolute integral of the observation is finite on each.
\begin{enumerate}
\item In the first version lengths are bounded uniformly over starts and inputs. The absolute integral is bounded by $C H(a)$ and for each $n\in W_a$ some finite forward segment has signed integral at least $c_* n^2$.
\item In the second version the length is bounded by $C(1+H(a))$ and for each $n\in W_a$ some finite forward segment has length at least $c_{**} n^2$ for a fixed $c_{**}>0$.
\end{enumerate}
\end{prop}
\begin{proof}
If $bRz=0$ every derivative vanishes. Otherwise the scalar coefficient $bR^m(R^2+t^2)$ is a nonzero constant, and $z$ cannot vanish in finite time. Thus $p$ is strictly monotone between the two extreme values on its circle. These are its limits as time tends to either end of the line, since a limit in the open interval would bound $|\dot p|$ away from zero. The clock travels a semicircle of length at most $\pi$.

Write $\tau$ for the new time. Set
\begin{equation}\label{eq:angleclock}
       d\theta=btR^m z^2\,d\tau=\frac{t}{R^2+t^2}\,dp .
\end{equation}
By homogeneity $v$ follows the normalized sphere flow in time $\theta$, and $S\,d\tau=\widehat G_a(v)\,d\theta$. For $t=0$ the direction is constant and $S=0$. The clock can run backwards, but its orientation is fixed along any one orbit. Total elapsed absolute time satisfies
\[
            \int_{\R}|d\theta|
                \le\frac{2|t|}{R^2+t^2}\le\frac1R .
\]
If $M$ bounds $|\widehat A_a(v)v|$ on the old sphere, the length of $y$ is at most $RM/R=M$. The absolute observation integral is bounded by the entire integral of the nonnegative normalized observation on one orbit. The length of the extra pair is its constant radius times this absolute integral over the corresponding interval. These statements prove all upper bounds and also individual finiteness for infinite $W_a$.

For the reverse estimates take $b=1/4$, $p=0$ initially, and $t=R>0$ as small as desired. In the second version take the added pair of radius $1/4$. Use the remaining norm for positive $z$. Then $z(0)$ stays bounded below as $R\downarrow0$. The forward time range in \eqref{eq:angleclock} has length $z(0)/(2R)$, so any prescribed finite forward interval of the old sphere flow can be realized, including its final point by choosing strict excess time. Theorem~\ref{thm:sphere} and \eqref{eq:normalized} give the positive integral in part 1. The extra pair gives part 2 with $c_{**}=c_*/4$.
\end{proof}

\begin{remark}
One can think of the factor $t/(R^2+t^2)$ as the result of optimizing a duration under a length constraint. Both numerator and denominator in the polynomial equations vanish in the singular limit. The quotient is used only to compare trajectories. No division by a possibly zero state variable occurs in the field.
\end{remark}

\section{A quadratic transfer theorem}\label{sec:transfer}

The next construction applies to both versions of the finite clock. We give the general statement to isolate what is needed from the sphere. Throughout the transfer, replace the symbols $N,m$ by the ambient sphere-space dimension and the skew degree of the data being transferred. Thus in the preceding application the new $m$ is the old $m+4$.

\subsection{Input data and conclusions}

Use the unit sphere in $\R^N$ with data
\begin{equation}\label{eq:data}
                \dot v=A(v)v=f(v),\qquad S(v)\in\R ,
\end{equation}
where $A$ is a skew matrix and the entries of $A$ and $S$ are homogeneous polynomials of the same degree $m\ge2$. The zero polynomial is allowed. Suppose their coefficients belong to a fixed bounded set. Uniform estimates in what follows depend only on $N,m$ and this bound. Define
\begin{align}
 B_f&=\sup_{v(0)}\int_{\R}|f(v(\tau))|\,d\tau,\\
 B_S&=\sup_{v(0)}\int_{\R}|S(v(\tau))|\,d\tau .
\end{align}
Write $B_f^+, B_S^+$ for the analogous forward suprema. We distinguish the absolute integral $B_S$ from
\[
             I_S^+=\sup_{v(0),\,T\ge0}
                    \left|\int_0^T S(v(\tau))\,d\tau\right|.
\]
If the observable has fixed sign on each orbit then $I_S^+=B_S^+$. In particular this is true of \eqref{eq:signed} even though the sign may differ from orbit to orbit.

\begin{thm}[Quadratic transfer]\label{thm:transfer}
There is a fixed-dimensional homogeneous quadratic field with a base variable $Z$ and a scalar $q$ whose velocity depends only on $Z$. The base preserves $|Z|^2$. The field depends affinely over $\Q$ on the input coefficients. For some uniform $c,C>0$ it satisfies
\begin{align}
 c I_S^+&\le\amp\le 1+C(1+B_S),\label{eq:transgain}\\
 c \max(B_f^+,B_S^+)&\le\length_+
                  \le\length\le C(1+B_f+B_S).\label{eq:translength}
\end{align}
The $q$ coordinate may be dropped if $S=0$.

If every individual sphere orbit has finite length and finite absolute observation integral, every lifted orbit has finite entire length, even when the two suprema are infinite. If $S$ vanishes at sphere equilibria, the set of lifted equilibria is determined by the set of sphere equilibria and the fixed lift parameters. If in addition every nonconstant sphere orbit has distinct equilibrium limits, every nonconstant lifted orbit does also, assuming the individual finiteness hypotheses.
\end{thm}

The affine dependence in this theorem means that one and the same rational choice of scalar parameters works throughout the bounded coefficient range. Consequently, applying the transfer to data with common denominator $1+a$ and then scaling the entire output by $1+a$ preserves the form of an affine pencil.

\subsection{Tensor coordinates}

Equip $V_j=(\R^N)^{\otimes j}$ with the tensor product of the standard inner products. Thus $|x_1\otimes\cdots\otimes x_j|=\prod_i |x_i|$. We use full powers, so a coefficient of a monomial can be assigned to any one ordering of its indices. Fix an ordering convention once and extend polynomial coefficients linearly. In particular there are a skew-matrix-valued linear map $\mathcal B$ on $V_m$ and a linear functional $\ell$ such that
\begin{equation}\label{eq:linear}
       \mathcal B(v^{\otimes m})=A(v),\qquad
       \ell(v^{\otimes m})=S(v).
\end{equation}
Use the same convention in the two halves of each skew pair. Operator norms of these linear maps are uniformly bounded. This follows by finite dimensionality, or by bounding each coefficient separately in the elementary tensor basis.

For a skew operator $B$ on $\R^N$ denote its infinitesimal action on $V_j$ by
\[
  B_j=\sum_{i=1}^j I^{\otimes(i-1)}\otimes B\otimes I^{\otimes(j-i)} .
\]
It is skew, and $\|B_j\|\le j\|B\|$. It differentiates $x^{\otimes j}$ when $x'=Bx$, even if $B$ is evaluated along a time-dependent curve. Define $C_j(d,Y)\in\R^N$ for $d\in V_j$ and $Y\in V_{j-1}$ by
\begin{equation}\label{eq:contraction}
           \langle z,C_j(d,Y)\rangle
                   =\langle z\otimes Y,d\rangle .
\end{equation}
This map is bilinear and $|C_j(d,Y)|\le |d||Y|$. In particular
\[
      C_j(x^{\otimes j},x^{\otimes(j-1)})=|x|^{2j-2}x .
\]
These identities also specify the operations over rational coordinates without requiring any orthogonalization of a symmetric power. See \cite{landsberg} for general background on tensor coordinates.

\subsection{Equations}

Take three real scalars $h,c,D$, a vector $x=Y_1$, and $Y_j,d_j\in V_j$ for $2\le j\le m$. These coordinates constitute $Z$. The letter $c$ here is a state variable, independent of the earlier frequency notation. All unqualified sums in the lift run from $2$ to $m$. Fix a small positive rational $\eps$. Put
\begin{align}
 B&=\mathcal B(Y_m), &
 T&=\sum_j C_j(d_j,Y_{j-1}),\\
 g&=|x|^2+\sum_j |Y_j|^2+c^2-\eps hc,&
 \sigma&=D^2+\sum_j|d_j|^2 .
\end{align}
Use physical time and the following equations.
\begin{subequations}\label{eq:lift}
\begin{align}
 \dot h&=\sigma,\label{eq:h}\\
 \dot D&=g-hD,\qquad \dot c=D(\eps h-c),\label{eq:D}\\
 \dot x&=Bx-Dx-T,\label{eq:x}\\
 \dot Y_j&=B_jY_j-DY_j+h d_j,\label{eq:Y}\\
 \dot d_j&=B_jd_j+x\otimes Y_{j-1}-hY_j-hd_j,\label{eq:d}\\
 \dot q&=h\ell(Y_m).\label{eq:q}
\end{align}
\end{subequations}
The base dimension is $3+N+2\sum_{j=2}^m N^j$. Each term is homogeneous quadratic, including $B_jY_j$ since $B_j$ is linear in $Y_m$. Only $\mathcal B$ and $\ell$ use the sphere coefficients.

\begin{lem}[Energy identity]\label{lem:energy}
The quantity
\[
             |Z|^2=h^2+D^2+c^2+|x|^2+
                              \sum_j(|Y_j|^2+|d_j|^2)
\]
is constant. Every solution exists on $\R$.
\end{lem}
\begin{proof}
Compute half the derivative. Skew terms give zero. The pairing of $x$ with $-T$ cancels the sum of the pairings of $d_j$ with $x\otimes Y_{j-1}$ by \eqref{eq:contraction}. The cross terms $h\langle Y_j,d_j\rangle$ cancel in pairs. What remains is
\begin{align*}
 h\sigma+Dg-hD^2+cD(\eps h-c)
       -D\Big(|x|^2+\sum_j|Y_j|^2\Big)-h\sum_j|d_j|^2=0.
\end{align*}
Bounded continuation gives completeness of the base. The shear rate $\dot q$ is bounded on each base sphere, which suffices for existence on all finite intervals.
\end{proof}

This calculation is also the reason for the feedback $T$. Without it one could impose a series of driven equations for the moments, but the base would have no such conservation proof. Accounting for $T$ will require the scalar system in Section~\ref{sec:tracking}.

\subsection{An exact copy and the lower bounds}

Let $r_0>0$ be the unique positive root of
\begin{equation}\label{eq:r0}
                   \sum_{j=1}^m r_0^{2j}=\eps^2/4 .
\end{equation}
Existence and uniqueness follow from strict increase from zero to infinity. Introduce the conditions
\begin{equation}\label{eq:copy}
 h=1,\quad c=\eps/2,\quad D=0,\quad d_j=0,\quad
 x=r_0v,\quad Y_j=x^{\otimes j},\quad |v|=1.
\end{equation}
Here $g=\sigma=0$. If $v$ follows \eqref{eq:data} in time $\tau=r_0^m t$, then \eqref{eq:linear} shows that $\dot x=Bx$. Differentiating $x^{\otimes j}$ gives exactly \eqref{eq:Y}, and \eqref{eq:d} vanishes. Thus the indicated set is invariant and
\[
            \dot q=r_0^m S(v),\qquad
            q(t)-q(0)=\int_0^{r_0^m t} S(v(\tau))\,d\tau.
\]
Every desired segment therefore occurs with $q(0)=0$ at the fixed initial norm $K_0=\sqrt{1+\eps^2/2}$. Projection onto $x$ gives $r_0$ times the sphere length, and projection onto $q$ gives the absolute observation integral for variation. Scaling by $1/K_0$ proves both lower bounds of Theorem~\ref{thm:transfer} with constants depending only on the fixed $\eps,m$. No root of \eqref{eq:r0} occurs in a coefficient of the field.

\section{Confinement by a monotone coordinate}\label{sec:confine}

If $Z=0$ the entire solution is constant. By homogeneity work henceforth on $|Z|=1$. We can ignore the initial value of $q$ when studying displacement, since no right side uses $q$. The base ranges over a compact sphere independent of the input, and the velocities of both base and shear are uniformly bounded there.

\subsection{Good intervals}

Choose a small constant $\delta>0$ and later take $0<\eps<\delta/4$. Explicitly, estimates below first give restrictions on $\delta$ independent of $\eps$ in this range, and we then fix both. Call a point good when $h>1/2$ and
\begin{equation}\label{eq:good}
             \max\big(|x|,|c|,|D|,\max_j|Y_j|,
                               \max_j|d_j|\big)<\delta h.
\end{equation}
A good interval consists entirely of good points. We allow a finite right or left endpoint by continuous extension in any estimate that uses only weak inequalities there.

\begin{lem}\label{lem:bad}
On the part of a trajectory where $h\ge0$, each unit time interval which is not good costs at least a fixed positive increase of $h$. The lower bound is uniform in the sphere coefficients.
\end{lem}
\begin{proof}
If there were no such lower bound, consider unit intervals with increase tending to zero. Translate them to $[0,1]$ and pass to a subsequence on which initial base points and all sphere coefficients converge. This is possible after taking the closure of the bounded coefficient set. The limiting field has the same skew and energy identities. Uniform convergence of the solutions on $[0,1]$ follows by the continuous dependence theorem or the integral equation and a uniform Lipschitz estimate on the base ball.

The limiting increase is zero. By \eqref{eq:h} and continuity $D=d_j=0$ throughout. Equation \eqref{eq:D} gives $g=0$, that is,
\[
 |x|^2+\sum_j |Y_j|^2+(c-\eps h/2)^2=\eps^2 h^2/4 .
\]
Here $h$ cannot vanish on the unit sphere. In fact $|Z|^2=h^2+\eps hc$ and $0\le c\le\eps h$, so $h\ge(1+\eps^2)^{-1/2}>1/2$. All other coordinates have norm at most $\eps h$. The entire limiting interval is good with strict margins, contradicting uniform convergence from intervals containing a bad point.
\end{proof}

Since $-1\le h\le1$ and $h$ is nondecreasing, partitioning the nonnegative portion into unit intervals gives a uniformly bounded number of intervals that are not good. Partial endpoint intervals of length at most one may be included in the exceptional set. For an unbounded portion use the integer grid, leaving only pieces adjacent to finite endpoints. The union of the exceptional intervals costs a bounded amount of length and absolute shear variation. Joining consecutive good intervals gives a uniformly bounded number of good stretches. Reversal and negation give the same conclusions on the nonpositive portion with the corresponding orientation. A zero interval of positive length would give $\sigma=0$ and $g=0$ with $h=0$, impossible on $|Z|=1$.

This use of reversal applies to trajectories in the entire ambient space. In particular there is no assumption that the negative half of the base lies in a repelling invariant submanifold. The bound on the number of bad intervals is independent of how close a start is to such a set.

\subsection{Normalized variables}

On a good stretch divide each base variable other than $h$ by $h$ and introduce time $s$ by $ds=h\,dt$. For readability, denote the divided variables by the same letters and use $h$ for the original height. Quantities $B,T,\sigma$ below are formed from the divided variables. Keep $q$ undivided. Direct differentiation gives
\begin{subequations}\label{eq:norm}
\begin{align}
 x'&=Bx-(D+\sigma)x-T,\label{eq:nx}\\
 Y_j'&=B_jY_j-(D+\sigma)Y_j+d_j,\\
 d_j'&=B_jd_j+x\otimes Y_{j-1}-Y_j-(1+\sigma)d_j,\\
 q'&=h\ell(Y_m).\label{eq:nq}
\end{align}
\end{subequations}
Indeed, if $\widetilde x$ is the original variable, then
\[
  \frac{d}{ds}(\widetilde x/h)=
      \frac{\dot{\widetilde x}}{h^2}
           -\frac{\widetilde x}{h}\frac{\dot h}{h^2}.
\]
In these coordinates $|D|\le\delta$, $\sigma\le m\delta^2$ and $\|B_j\|\le C\delta$ by linearity. Both the physical and normalized times have infinite range at the same endpoints since $1/2<h\le1$.

\section{Tracking the moments without fixing the radius}\label{sec:tracking}

When $x$ changes radius, the damping term $-Dx$ acts $j$ times in $x^{\otimes j}$ but only once in the equation for $Y_j$. Simply subtracting the powers would therefore leave a persistent inhomogeneous error. We allow each moment a scalar multiple that evolves with the orbit. No division by $|x|$ is used in this step.

\subsection{A triangular system}

Start at any finite left endpoint with $s=0$. Take $\alpha_1=1$ and solve
\begin{subequations}\label{eq:scalar}
\begin{align}
 b&=D+\sigma+\sum_j\beta_j\alpha_{j-1}|x|^{2j-2},\label{eq:scalarb}\\
 \alpha_j'&=\beta_j+(jb-D-\sigma)\alpha_j,\\
 \beta_j'&=\alpha_{j-1}-\alpha_j+(jb-1-\sigma)\beta_j
\end{align}
\end{subequations}
from $\alpha_j(0)=1,\ \beta_j(0)=0$ for $j\ge2$. The variables $D,\sigma,x$ are known functions on the given trajectory. These equations are used only in the proof.

\begin{lem}\label{lem:scalar}
Let $\xi$ be the list of $\alpha_j-1,\beta_j$ for $j\ge2$. For sufficiently small $\delta$ the solution exists on the entire remaining good stretch and satisfies
\begin{equation}\label{eq:scbound}
        |\xi|+|b|\le C\delta,\qquad \tfrac12\le\alpha_j\le2 .
\end{equation}
In addition, for a fixed stable matrix $M$,
\begin{equation}\label{eq:sclinear}
        |\xi'-M\xi|\le C\big(|D|+\sigma+\delta^2|\xi|\big).
\end{equation}
\end{lem}
\begin{proof}
With $D=\sigma=|x|=0$, the deviation equations are linear with block lower triangular matrix $M$. Each diagonal block is
\[
                  M_0=\begin{pmatrix}0&1\\-1&-1\end{pmatrix}.
\]
The subdiagonal coupling is the preceding $\alpha_{j-1}-1$ in the $\beta_j$ equation. The two eigenvalues of $M_0$ have real part $-1/2$. Hence for some constants $C_0,\gamma>0$,
\begin{equation}\label{eq:exp}
                  \|e^{sM}\|\le C_0 e^{-\gamma s}\qquad(s\ge0).
\end{equation}
For example, each Jordan block contributes a polynomial times $e^{-s/2}$ in norm, which is absorbed by taking $\gamma=1/4$. See \cite{hj} for the matrix exponential facts used here.

While $|\xi|\le1$, the extra sum in \eqref{eq:scalarb} has absolute value at most $C\delta^2|\xi|$, because $j\ge2$. Substitution gives \eqref{eq:sclinear}. In particular the error is at most $C_1\delta$ on this ball. Variation of constants from zero bounds $|\xi|$ by $C_0 C_1\delta/\gamma$ up to first exit. Choose $\delta$ making this less than $1/2$. There is no exit, and bounded continuation gives the assertion. The bound on $b$ follows from its formula.
\end{proof}

\subsection{The defect equations}

Define
\[
 U_j=Y_j-\alpha_j x^{\otimes j},\qquad
 W_j=d_j-\beta_j x^{\otimes j},\qquad U_1=0 .
\]
The symbol $W_j$ in the lift denotes a tensor defect only. Let $E(s)$ be the Euclidean norm of the list of these defects. Put
\begin{equation}\label{eq:H}
 H_1=T-\sum_j\beta_j\alpha_{j-1}|x|^{2j-2}x .
\end{equation}
Then $x'=Bx-bx-H_1$. By bilinearity we can write
\begin{align*}
 H_1=\sum_j\big\{C_j(W_j,Y_{j-1})
              +C_j(\beta_j x^{\otimes j},U_{j-1})\big\}.
\end{align*}
Every factor paired with a defect is small by \eqref{eq:good} and Lemma~\ref{lem:scalar}, so $|H_1|\le C\delta E(s)$.

Denote by $L_j(x,H_1)$ the sum of the $j$ tensors obtained by replacing one slot of $x^{\otimes j}$ by $H_1$. Its norm is at most $j|x|^{j-1}|H_1|$. The derivative of $x^{\otimes j}$ is
\[
 B_j x^{\otimes j}-jb x^{\otimes j}-L_j(x,H_1).
\]
Subtracting the differentiated approximants in \eqref{eq:norm} gives exactly
\begin{align}
 U_j'={}&B_j U_j-(D+\sigma)U_j+W_j
                         +\alpha_j L_j(x,H_1),\label{eq:du}\\
 W_j'={}&B_j W_j+x\otimes U_{j-1}-U_j
          -(1+\sigma)W_j+\beta_j L_j(x,H_1).\label{eq:dw}
\end{align}
For example the coefficient of $x^{\otimes j}$ in the first difference is $\beta_j-(D+\sigma)\alpha_j-\alpha_j'+jb\alpha_j$, zero by \eqref{eq:scalar}. This is where the scalar correction removes radial forcing.

\begin{lem}[Exponential alignment]\label{lem:defects}
For sufficiently small $\delta$, with $\lambda>0$ independent of the input and of further decreases of $\delta$,
\begin{align}
 E(s)&\le C E(0)e^{-\lambda s},&
 |H_1(s)|&\le C\delta^2 e^{-\lambda s}.\label{eq:align}
\end{align}
The integral of the sum of the speeds of the defects is at most $C E(0)$.
\end{lem}
\begin{proof}
The constant part of \eqref{eq:du}--\eqref{eq:dw} consists of copies of $M_0$. The remaining terms have combined norm at most $C\delta E(s)$, including $x\otimes U_{j-1}$ and the replacement sums. The exponential estimate for the constant part and variation of constants give
\[
 e^{\gamma s} E(s)\le C_0 E(0)+
          C_2\delta\int_0^s e^{\gamma v}E(v)\,dv .
\]
Gronwall's inequality \cite{gronwall} and $C_2\delta\le\gamma/2$ give the first bound with $\lambda=\gamma/2$. Initially $E(0)\le C\delta$, giving the bound on $H_1$. Equations \eqref{eq:du}--\eqref{eq:dw} bound the speeds by $C E(s)$, which is integrable with the stated estimate.
\end{proof}

\begin{remark}
The use of the full tensor norm in the contraction is convenient here. The linearized system for the defects is uniformly stable even at $x=0$, where the powers themselves fail to supply angular coordinates. The lower bound on $|x|$ needed in the next section will come from an explicit comparison curve, without a uniform lower bound on the limiting radius.
\end{remark}

\section{Angular comparison and the observation integral}\label{sec:shadow}

\subsection{A moving threshold}

Write $\rho=|x|$ in normalized coordinates. At positive radius, skewness of $B$ gives
\begin{equation}\label{eq:radial}
        \rho'=-b\rho-\langle x/\rho,H_1\rangle .
\end{equation}
Hence $|\rho'|\le C\delta\rho+C\delta^2 e^{-\lambda s}$. This estimate holds almost everywhere including the zero set, since the derivative of an absolutely continuous scalar function is zero almost everywhere on each of its level sets. The zero set will require no division by $\rho$.

\begin{lem}\label{lem:barrier}
The stretch splits into an initial portion with $\rho\le\delta e^{-\lambda s/2}$ and a final portion with $\rho\ge\delta e^{-\lambda s/2}$. Either portion may be empty.
\end{lem}
\begin{proof}
At equality the radius is positive and differentiable. The lower bound on $\rho'$ gives
\[
       \rho'\ge -C\delta(1+e^{-\lambda s/2})\rho
                                  >-\lambda\rho/2
\]
for small $\delta$. The rightmost expression is the derivative of the threshold. Every crossing is strictly upward, so there is at most one.
\end{proof}

On the initial portion
\[
 |\ell(Y_m)|\le C(\rho^m+E(s)),\qquad
 |x'|\le (\|B\|+|b|)\rho+|H_1|.
\]
Both have uniformly bounded integral, including for an infinite initial portion. For this part of the proof even the cruder estimate $\|B\|\le C$ suffices.

\subsection{Comparison by terminal data}

On the final portion, starting at $s_0$, put
\[
             u=x/\rho,\qquad w=\alpha_m\rho^m .
\]
The speed factor $w$ is positive and at most $2\delta^m$. It is important that the same factor occurs for the simulated vector field and the observable. From \eqref{eq:linear} and the defect identities,
\begin{align}
 B&=wA(u)+\mathcal B(U_m),\label{eq:Bangle}\\
 \ell(Y_m)&=w S(u)+\ell(U_m).\label{eq:obsangle}
\end{align}
Thus
\begin{align}
 u'&=w f(u)+e,\label{eq:angular}\\
 e&=\mathcal B(U_m)u-\rho^{-1}(I-uu^\top)H_1,\nonumber\\
 |e(s)|&\le C\delta e^{-\lambda s/2}.\nonumber
\end{align}
The scalar term $-bx$ drops out. Only $H_1$ is divided by $\rho$, so the threshold and \eqref{eq:align} give the last inequality.

\begin{lem}[Comparison on a variable clock]\label{lem:comparison}
Let $f$ generate a complete smooth flow $\phi_\tau$ on a unit sphere, with
$\|D\phi_\tau\|\le e^{J|\tau|}$ for some $J\ge0$. Suppose on $[s_0,b_*)$ that $u'=w f(u)+e$ with $0\le w\le W$ and $|e|\le K e^{-\mu s}$, where $JW<\mu$. Put $\theta(s)=\int_{s_0}^s w$. Then some $u_0$ on the sphere satisfies
\begin{equation}\label{eq:compare}
     |u(s)-\phi_{\theta(s)}(u_0)|
                  \le K e^{-\mu s}/(\mu-JW).
\end{equation}
This holds with a finite or infinite right endpoint.
\end{lem}
\begin{proof}
For fixed $s$ and $s\le t<b_*$ consider
\[
                 V_s(t)=\phi_{\theta(s)-\theta(t)}(u(t)).
\]
The derivative of the flow sends the vector field to itself at the image point. Differentiating $V_s$ therefore cancels the term involving $w(t)$ and gives
\[
              |V_s'(t)|\le K e^{JW(t-s)-\mu t}.
\]
This bound has integral at most the right side of \eqref{eq:compare}. The curve has a limit $u_*(s)$ on the sphere as $t\to b_*$. Since $V_s(s)=u(s)$ the bound passes to that limit. By the group law $V_s(t)=\phi_{\theta(s)}(V_{s_0}(t))$, so $u_*(s)=\phi_{\theta(s)}(u_*(s_0))$. This is the required curve.
\end{proof}

For \eqref{eq:angular} take $J$ uniformly from a derivative bound for $f$ on the sphere, using the variational equation. Shrink $\delta$ so that $2J\delta^m<\lambda/4$. The lemma with $\mu=\lambda/2$ gives a comparison $u_*$. The difference has a uniformly bounded $L^1$ norm. Unlike a comparison initialized at $s_0$ with $u(s_0)$, the point $u_0$ supplied by the lemma can depend on the entire future segment. We are estimating a supremum over starts, so such dependence is allowed.

\begin{prop}\label{prop:angular}
On a good stretch with finite left endpoint the shear variation is bounded by a uniform constant plus the absolute observation integral along a single sphere orbit. On the final portion the length of the unit direction is bounded by a uniform constant plus the length of that same orbit.
\end{prop}
\begin{proof}
The initial estimate was proved after Lemma~\ref{lem:barrier}. For the remaining shear use $|h|\le1$ in \eqref{eq:nq}. From \eqref{eq:obsangle},
\begin{align*}
 \int |q'|\,ds
 &\le C\int E(s)\,ds
       +\int w\, |S(u_*)|\,ds\\
 &\hspace{1.2em}+\Lip(S)\int w\, |u-u_*|\,ds .
\end{align*}
The first and last terms are uniformly bounded by \eqref{eq:align} and \eqref{eq:compare}. In the middle term change time to $\theta$, which is increasing. Its range can be bounded or unbounded. In either case the term is at most the entire absolute integral for the sphere orbit from $u_0$.

Similarly \eqref{eq:angular} gives
\[
 |u'|\le w|f(u_*)|+w\Lip(f)|u-u_*|+|e|,
\]
and the first term integrates to the length of the corresponding sphere segment. Uniform Lipschitz bounds here follow from polynomial derivative bounds on the unit ball.
\end{proof}

\subsection{A stretch infinite to the left}

The difference between pointwise and uniform finiteness is especially important here. If $B_S=\infty$, bounding the observation on each finite truncation by a different sphere orbit gives no reason for the whole integral to converge.

\begin{lem}\label{lem:left}
On a good stretch with left endpoint $-\infty$ there are solutions of \eqref{eq:scalar} satisfying \eqref{eq:scbound} on the whole stretch with $U_j=W_j=0$ identically. Either $x=0$ throughout or the direction follows a single exact sphere orbit with increasing clock. The first alternative gives zero observation.
\end{lem}
\begin{proof}
Start the scalar equations with the stated initial data at a sequence of earlier times tending to $-\infty$. Normalized time tends to $-\infty$ as well. The scalar estimates are uniform in those starts. The derivatives are uniformly bounded on compact intervals by \eqref{eq:scalar}. By compactness and a diagonal subsequence the solutions converge locally uniformly to a solution on the whole interval, using the integral equations to pass to the limit. At each fixed time \eqref{eq:align} forces the limiting defects to vanish. Hence $H_1=0$ and $x'=Bx-bx$. Along this trajectory this is a homogeneous linear equation with continuous coefficients, so $x$ is identically zero or never zero. In the latter case \eqref{eq:angular} holds with $e=0$ and $w>0$. Integrating the clock from one interior point proves the assertion on the entire stretch. If $x=0$ then $Y_m=0$.
\end{proof}

For either alternative the conclusions on angular length and observation variation extend to such stretches, using a two-sided sphere orbit when necessary. All estimates are valid on subintervals of a single stretch, without any change of comparison orbit. In the next section we need a different argument for radial motion. Its constants will be independent of both endpoints.

\section{Variation in the normal coordinates}\label{sec:normal}

The height equation pays for the integral of $D^2+\sum|d_j|^2$. This does not pay for $\int |D|$. For instance a function decaying as $1/(1+s)$ has precisely the wrong distinction between its first and second powers. The proof below gets a one-sided $L^1$ bound and uses the radial equation to control the other side after multiplication by $\rho$. This avoids assuming a spectral gap at points where the radius vanishes.

\subsection{A single entry into an invariant region}

Return temporarily to physical coordinates on a finite good interval, with $|Z|=1$. Set
\[
       U=1-h^2-\eps hc,\qquad y_0=\eps h-c.
\]
Here $U$ is a scalar and carries no tensor index. The conservation identity means $g=U-\sigma$. Direct differentiation yields
\begin{align}
 \dot D&=U-hD-\sigma,\label{eq:D2}\\
 \dot U&=-\eps h y_0D-(2h+\eps c)\sigma,\label{eq:U2}\\
 \dot y_0&=\eps\sigma-Dy_0,\qquad \dot h=\sigma.\label{eq:y02}
\end{align}
In particular $\int\sigma\,dt\le2$ with no dependence on the length of the interval.

\begin{lem}\label{lem:sign}
Every finite good interval can be split into at most two consecutive intervals such that on the first $\int D_-\,dt\le C$ and on the second $D_+=0$, where $D_\pm=\max(\pm D,0)$. Either interval may be empty.
\end{lem}
\begin{proof}
Set $\kappa=1/4$ and $V=U-\kappa D$. Then
\begin{align*}
 \dot D &=-(h-\kappa)D+V-\sigma,\\
 \dot V &=-\kappa V+
   \big(\kappa(h-\kappa)-\eps h y_0\big)D
                -(2h+\eps c-\kappa)\sigma .
\end{align*}
The coefficient of $D$ in the second equation is positive for small $\delta$, since $h>1/2$, $|y_0|\le\eps+\delta$ and $\eps<\delta/4$. The two forcing terms are nonpositive. The region $D\le0,V\le0$ is forward invariant within the interval. Indeed the derivative of $D_++V_+$ is at most a fixed multiple of this sum almost everywhere, so an initial zero persists.

Before entry, wherever $D<0$ we have $V>0$ and $\dot D\ge |D|/4-\sigma$. It follows almost everywhere before entry that
\[
               \dot D_-\le -D_-/4+\sigma .
\]
Integrating and using $D_-\le1$ and the bound for $\int\sigma$ gives the first claim. From entry onward the second claim follows by invariance. If the region is never entered only the first estimate is needed.
\end{proof}

\begin{prop}\label{prop:normal}
The total variations of $h,c,D$ are bounded by uniform constants on each finite good interval.
\end{prop}
\begin{proof}
The height is monotone and bounded. On either part of Lemma~\ref{lem:sign}, one sign of $D$ has bounded integral. Also $|y_0|$ is bounded and by \eqref{eq:y02}
\[
             \frac{d}{dt}|y_0|=-D|y_0|+O(\sigma)
\]
almost everywhere. Integration bounds $\left|\int D|y_0|\,dt\right|$. The contribution from the controlled sign of $D$ has bounded absolute integral, so the other sign has bounded absolute integral as well. Equivalently,
\begin{equation}\label{eq:dy}
                 \int |D y_0|\,dt\le C .
\end{equation}
This bounds the variation of $c$ by \eqref{eq:D} and that of $U$ by \eqref{eq:U2}. Since $h>1/2$, $U/h$ has bounded variation.

Put $Z_0=D-U/h$. From \eqref{eq:D2},
\[
                 \dot Z_0=-hZ_0-\sigma-\frac{d}{dt}(U/h).
\]
The last two terms have bounded absolute integral. The integrating factor gives for the interval $[t_0,t_1]$
\[
 \int_{t_0}^{t_1}|Z_0|
      \le 2|Z_0(t_0)|+2\int_{t_0}^{t_1}\sigma+2\var_{[t_0,t_1]}(U/h).
\]
It suffices to bound the scalar evolution by $e^{-(t-s)/2}$ and integrate first in $t\ge s$. Finally $\dot D=-hZ_0-\sigma$ gives the asserted bound.
\end{proof}

\subsection{Recovering radial variation}

Return to normalized coordinates on any of the pieces in Lemma~\ref{lem:sign}. The normalized $D$ equals physical $D$ divided by $h$ and $ds=h\,dt$, so the one-sided integral estimate persists exactly. Similarly the normalized $\sigma$ has integral at most twice that of physical $\sigma$. We prove bounds on arbitrary finite truncations, using the scalar solution already chosen on the full stretch. In particular the starting deviations at the truncation need not vanish.

\begin{lem}\label{lem:weighted}
On every such finite piece $I$,
\begin{equation}\label{eq:weighted}
     \int_I \rho|\xi|\,ds
          \le C\left(1+\int_I \rho|D|\,ds\right).
\end{equation}
The constant can be chosen independently of further decreases of $\delta$.
\end{lem}
\begin{proof}
Using \eqref{eq:radial} and \eqref{eq:scalarb} we have almost everywhere
\begin{equation}\label{eq:r2}
       |\rho'+D\rho|
           \le \sigma\rho+C\delta^2|\xi|\rho+|H_1|.
\end{equation}
At zeros of $\rho$ use the almost everywhere derivative of $\rho$ as above. The product $\zeta=\rho\xi$ is absolutely continuous and
\[
 \zeta'=M\zeta+R,\qquad
 |R|\le C\big(\rho|D|+\sigma+|H_1|+\delta|\zeta|\big).
\]
Indeed, multiply \eqref{eq:sclinear} by $\rho$ and estimate the term $\rho'\xi$ by \eqref{eq:r2}, using $|\xi|\le C\delta$ and $\rho\le1$. Variation of constants with \eqref{eq:exp}, followed by integration over $I$, gives
\[
 \int_I |\zeta|\le
 \frac{C_0}{\gamma}\left(|\zeta(\inf I)|+\int_I |R|\right).
\]
All terms except $\int\rho|D|$ and the last term involving $\zeta$ are uniformly bounded. This uses \eqref{eq:align}, or $H_1=0$ for the limiting scalar solution. Choose $\delta$ so that the coefficient of $\int|\zeta|$ on the right is below $1/2$ and absorb it. The estimates were made on finite intervals, so this manipulation does not subtract infinite quantities.
\end{proof}

\begin{lem}\label{lem:radial}
On the full good stretch,
\[
 \int\big(\rho |D|+\rho|\xi|+|\rho'|+\rho|\xi'|\big)\,ds\le C.
\]
\end{lem}
\begin{proof}
Use \eqref{eq:r2} and \eqref{eq:weighted} on a finite piece. Since the endpoints of $\rho$ are bounded,
\[
   \left|\int_I D\rho\,ds\right|
        \le C_1+C_2\delta^2\int_I \rho|D|\,ds .
\]
If $A_\pm=\int_I D_\pm\rho\,ds$, then
\[
       A_++A_-=|A_+-A_-|+2\min(A_+,A_-).
\]
The minimum is uniformly bounded by the one-sided estimate and $\rho\le1$. Choosing $C_2\delta^2<1/2$ gives the bound for $\int\rho|D|$. Now \eqref{eq:weighted} gives the second bound, \eqref{eq:r2} gives the third and \eqref{eq:sclinear} the last.

Only two pieces are needed on any truncation, with constants independent of the truncation. Let the truncations increase to the full stretch and use monotonicity of integrals of nonnegative functions.
\end{proof}

The factors $\rho$ in this result cost nothing when differentiating the moment approximations. This is the advantage of working with the powers of the actual vector $x$. Estimating the unweighted derivatives of all scalar coefficients would require extra information when their corresponding powers are small.

\subsection{Reassembling all coordinates}

\begin{prop}\label{prop:base}
On any good stretch with normalized variables, there is one sphere orbit $v_*$ for which
\[
  \int \left(|x'|+\sum_j(|Y_j'|+|d_j'|)\right)\,ds
       \le C\left(1+\int_{\R}|f(v_*(\theta))|\,d\theta\right).
\]
When no angular comparison is needed any sphere orbit may be used.
\end{prop}
\begin{proof}
On the part below the threshold, $\int|x'|$ has already been bounded. Above it use
\[
                         |x'|\le |\rho'|+\rho |u'|
\]
and Proposition~\ref{prop:angular} with Lemma~\ref{lem:radial}. For a stretch infinite to the left use Lemma~\ref{lem:left} in place of the threshold argument.

For each $j$, differentiating $Y_j=\alpha_j x^{\otimes j}+U_j$ gives
\[
     |Y_j'|\le |\alpha_j'|\rho^j+
              j|\alpha_j|\rho^{j-1}|x'|+|U_j'|.
\]
The first term has bounded integral since $\rho^j\le\rho$ and $\alpha_j'$ is a component of $\xi'$. The second uses the bound just proved, and the last uses Lemma~\ref{lem:defects}. The calculation for $d_j$ replaces $\alpha_j,U_j$ by $\beta_j,W_j$ and gives the same bound.
\end{proof}

Returning to physical coordinates multiplies each of the displayed coordinates by $h$ and changes time monotonically. For any bounded vector curve $X$,
\[
       \var(hX)\le \sup |h|\var(X)+\sup |X|\var(h).
\]
Hence the full physical base satisfies the same type of length bound, using Proposition~\ref{prop:normal} for the three scalars. This passage uses only bounded variation and does not assume that time in the physical and angular systems tends to infinity simultaneously.

\section{Completion of the transfer}\label{sec:endtransfer}

\subsection{Choice of constants}

We collect the choices to clarify the uniformity over input coefficients. First fix the coefficient bound, degree and dimension in \eqref{eq:data}. These give the uniform bounds on $\mathcal B,\ell$, the derivative constant $J$ and all constants for contractions of tensors of the indicated orders. The constant matrices in the scalar and defect equations are fixed. Choose exponential bounds for them and for the defect decay use $\lambda=\gamma/2$ as in Lemma~\ref{lem:defects}.

Begin with $\delta<1/4$ and $0<\eps<\delta/4$. The estimates that require further smallness are as follows.
\begin{enumerate}
\item The scalar first exit must be excluded, and the exponential deficit in the defect estimate must be at most $\gamma/2$.
\item The threshold derivative must dominate the radial error and $2J\delta^m$ must be less than $\lambda/4$.
\item The two coefficients required positive in Lemma~\ref{lem:sign} must stay positive.
\item The two absorption coefficients in Lemmas~\ref{lem:weighted} and~\ref{lem:radial} must be below $1/2$.
\end{enumerate}
In all these requirements the constants multiplying positive powers of $\delta$ are bounded as $\delta$ decreases. In the last one only the one-sided integral estimate inside a good interval is used. No bound for the \emph{number} of such intervals enters any smallness requirement. Now fix a suitable $\delta$, then a rational $\eps$ strictly between zero and $\delta/4$. Finally take the lower increase in Lemma~\ref{lem:bad}, which may be very small.

Only the rational $\eps$ occurs in the actual field. For a fixed arithmetic polynomial the existence of this common rational already suffices for existence of a computable reduction. A fixed finite tuple of rational coefficients can be built into a program. No input-dependent selection of a small parameter or of a compactness bound is involved.

\subsection{Uniform and individual bounds}

\begin{proof}[Proof of Theorem~\ref{thm:transfer}, estimates]
At unit base radius there are uniformly few good stretches and a uniformly bounded exceptional time in the two orientations. The exceptional contribution to length is bounded by the uniform speed bound there. On each good stretch use Proposition~\ref{prop:base} and the physical variation estimates for base length. Use Proposition~\ref{prop:angular} and Lemma~\ref{lem:left} for shear variation. Thus the variation of the scalar is at most $C(1+B_S)$ and base length at most $C(1+B_f)$. Each estimate has an individual version with a finite sum over actual comparison orbits in place of the supremum. This proves individual rectifiability under the stated pointwise assumptions, including when the suprema fail to be finite.

At initial base radius $r>0$, scale to unit base radius by \eqref{eq:scaling}. Base length and shear variation are multiplied by $r$ on scaling back. The scalar initial condition does not affect the variation. For unit starts in the full space $r\le1$, and the displacement of the scalar bounds the increase of the Euclidean norm because the base norm is fixed. The case $r=0$ is stationary. Together with the exact copy this proves \eqref{eq:transgain} and \eqref{eq:translength}.
\end{proof}

\subsection{All stationary points and all endpoint pairs}

\begin{proof}[Proof of Theorem~\ref{thm:transfer}, stationary and limiting assertions]
Assume that $S$ vanishes at sphere equilibria. At any stationary point with nonzero base, $\sigma=0$ by \eqref{eq:h}. Thus $D=d_j=0$. Then $g=0$, which forces $h\ne0$ by the sum of squares defining $g$. The remaining moment constraints from \eqref{eq:d} are
\[
                       Y_j=h(x/h)^{\otimes j}.
\]
If $x=0$, all moments vanish and $c$ is zero or $\eps h$. These are equilibria for every $q$. When $x\ne0$ put $x/h=\rho u$ for $|u|=1$, $\rho>0$. The constraint on $c$ is
\[
              \sum_{j=1}^m \rho^{2j}+(c/h-\eps/2)^2
                           =\eps^2/4 .
\]
Since $B=h\rho^m A(u)$, the $x$ equation is stationary exactly when $f(u)=0$. This suffices for the stationarity of all $Y_j$ by the tensor differentiation formula. The shear vanishes by the assumption on $S$. The zero base with any shear coordinate completes the list.

Under the individual finiteness hypotheses the equilibrium limits exist by Lemma~\ref{lem:length}. Suppose they coincide. The monotone height must then be constant, so $\sigma=0$ everywhere. Exactly the preceding algebraic constraints follow except that $f(u)=0$ has not yet been deduced. For nonzero base we have constant $h\ne0$, constant $c$ and constant $|x|$ by skewness. If $x=0$ the orbit is stationary. Otherwise $u$ follows the original sphere field at the constant nonzero speed factor $h\rho^m$. Its endpoint limits coincide by projection onto $x$. The hypothesis on sphere orbits makes it constant. This also makes the shear constant and completes the proof.
\end{proof}

\section{Proofs of the pencil and degree theorems}\label{sec:pencils}

\begin{proof}[Proof of Theorem~\ref{main:A}]
Take the first sphere of Proposition~\ref{prop:finite} as input to Theorem~\ref{thm:transfer}. The input family is bounded by the normalization \eqref{eq:normalized}. The clock variable $p$ is strictly monotone on every nonconstant sphere orbit, so the two limits given by finite length must be distinct. The observation vanishes at all sphere equilibria. The stationarity test there is common to every $a$.

The transfer gives a complete family satisfying the assertions about lengths and limiting points. By \eqref{eq:transgain} and \eqref{eq:translength},
\[
 c\sup(\{0\}\cup\{n^2:n\in W_a\})
       \ \le\ \amp\ \le\ 1+\length_+\ \le\ 1+\length\ \le\ C H(a).
\]
Since $\amp\ge1$, the left side can be replaced by $c'H(a)$ for some $c'>0$. The only coefficient dependence after the transfer is by terms of the form $(u+va)/(1+a)$ with fixed rationals $u,v$. This includes constant terms by taking $u=v$. Multiply by $1+a$ and then by a common positive integer. This is a positive constant change of time for each input, leaving all lengths, amplification and equilibrium sets unchanged. We have the required integer pencil. Lemma~\ref{lem:gain} and the characterization of $\fin$ finish the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:B}]
Use the second sphere and omit $q$. Now the Euclidean radius of the entire system is conserved. All upper bounds and limiting assertions follow from the corresponding assertions of Proposition~\ref{prop:finite} and Theorem~\ref{thm:transfer}. For the lower bound, projection onto the $x$ coordinate of \eqref{eq:copy} alone gives the required multiple of the sphere length after scaling to unit norm. In particular arbitrarily many turns of the last sphere pair cannot cancel in this estimate. Clear denominators as before. Proposition~\ref{prop:upper} gives the upper complexity bound and the same reduction from $\fin$ gives hardness.
\end{proof}

\subsection{Extending the degree}

\begin{proof}[Proof of Theorem~\ref{main:C}, degree assertion]
For any fixed $d\ge2$ append a scalar $r$ and use
\begin{equation}\label{eq:degree}
                \dot r=0,\qquad \dot Z=r^{d-2}F_a(Z)
\end{equation}
with $F_a$ from Theorem~\ref{main:A} on its full space. For $d=2$ the multiplier is identically one. Every orbit at fixed $r$ follows a constant time rescaling, perhaps reversed or stationary. At finite $H(a)$ the uniform entire length estimate gives a bound by $C H(a)|Z(0)|$ even in the reversed orientation. It gives stability of the enlarged system. If $H(a)=\infty$ take starts with $r=1$ and $|Z(0)|=1$. These starts have bounded norm and unbounded forward amplification as the start varies. Rescaling by homogeneity gives instability. The added dimension is independent of $d$, and padding by any further stationary coordinates does not change the answer. The upper bound is Proposition~\ref{prop:upper}.

For degree one, write the system as $\dot x=Mx$. A positive real part of an eigenvalue or a Jordan block of size greater than one at a purely imaginary eigenvalue gives an unbounded solution, using real or imaginary parts if necessary. Otherwise the exponential is bounded on the positive half-line by the Jordan formula. This is decidable for rational $M$ by real algebraic arithmetic, for example by testing for eigenvalues of positive real part and for a strict increase of the kernel dimension from $M-\lambda I$ to $(M-\lambda I)^2$ at some purely imaginary $\lambda$. These are first-order real field tests \cite{tarski,bpr}. This proves the degree assertion.
\end{proof}

At odd $d$ the equilibrium behavior on the slice $r=0$ in \eqref{eq:degree} is different from the slice $r=1$. The added stationary slice is harmless for uniform estimates precisely because entire lengths, including reversed time, were controlled. The same construction with $F_a^*$ proves the corresponding assertion for length under norm conservation in every degree $d\ge2$.

\subsection{Computable substitutions}

A function on $\N$ with values in $[1,\infty]$ is lower semicomputable if there is a uniform computable nondecreasing sequence of rational approximations with the indicated limit, allowing divergence to infinity. Equivalently one can enumerate all strict rational lower bounds, uniformly in the argument.

\begin{proof}[Proof of Theorem~\ref{main:C}, size assertion]
Given $g$, make program $a(i)$ enumerate exactly the positive $n$ for which $n^2<g(i)$. The strict inequality is semidecidable and the parameter can be inserted computably. For $1\le g(i)<\infty$ the largest integer strictly below $\sqrt{g(i)}$, using zero at the lower endpoint, has square at most $g(i)$ and at least $g(i)/4$ if $g(i)\ge4$. When $g(i)<4$ use the added one. Thus
\[
                 g(i)/4\le H(a(i))\le 2g(i).
\]
For infinite values both sides are infinite. Theorems~\ref{main:A} and~\ref{main:B} apply with constants fixed before $g$ was chosen.
\end{proof}

\section{Optimal bounds and effective information}\label{sec:optimal}

\subsection{Stable instances alone}

A decision procedure with a promise of stability has a trivial yes-or-no answer. Extracting a neighborhood or a bound under that promise is a different problem.

\begin{cor}\label{cor:promise}
There exists a computable sequence of stable integer homogeneous quadratic fields of a common dimension for which no computable sequence of positive rational radii guarantees containment in the unit ball from the corresponding open balls. The fields can be drawn from Theorem~\ref{main:A}. There is also a computable sequence from Theorem~\ref{main:B} with a finite uniform length bound for every member but no computable choice of such bounds.
\end{cor}
\begin{proof}
For the $i$th program on empty input let $g(i)$ be one if it never halts and $1+t$ if it first halts after $t$ steps. This positive finite function is lower semicomputable. A computable upper bound for $g$ would decide halting by waiting for that bound, contrary to \cite{turing}. Apply the size theorem. If the required rational radii existed, their reciprocals would be upper bounds for amplification by Lemma~\ref{lem:gain}. Multiplication by a sufficiently large fixed positive integer would majorize $g$. The same argument uses one plus the proposed bounds in the second pencil. The existence of a fixed integer is sufficient for the contradiction even without displaying its numerical value.
\end{proof}

In fact on these sequences every choice of integer upper bounds computes the halting set in the sense of Turing reducibility. The program implementing the reduction may contain the fixed comparison integer. Conversely, under the promise of finiteness, the halting oracle can find a bound by asking for each successive integer whether a strict violation exists, using Proposition~\ref{prop:upper}. Thus the information required for a majorant has an exact worst-case description.

\subsection{Uniform certificates}

\begin{cor}
There is no computably enumerable system of finite certificates sound and complete for stability within the pencil of Theorem~\ref{main:A}. The same holds for instability and, in Theorem~\ref{main:B}, for either answer to the uniform length question.
\end{cor}
\begin{proof}
A computably enumerable relation on indices and certificates has computably enumerable projection. Neither $\fin$ nor its complement is computably enumerable, by completeness and strictness of the arithmetical hierarchy \cite{post,soare}. Equivalently, both the halting set and its complement reduce to $\fin$, and the same is true for its complement.
\end{proof}

Here is an application in which the certificate question can be stated without a chosen enumeration of formal proofs. Consider a real homogeneous polynomial $V$ of even degree $2k>0$ satisfying, for some positive reals $\alpha,\beta$,
\begin{equation}\label{eq:certificate}
 \alpha |z|^{2k}\le V(z)\le\beta |z|^{2k},\qquad
                          \nabla V(z)\cdot F_a(z)\le0 .
\end{equation}
For fixed $k$ existence is a first-order real field condition on rational data. If it holds, integration gives $\amp(F_a)\le(\beta/\alpha)^{1/(2k)}$. Enumerating $k$ and using quantifier elimination would therefore give a sound semidecision for stability. It cannot be complete. This obstruction holds even when the coefficients of the candidate polynomial may be arbitrary real numbers.

\begin{prop}
There are stable members of Theorem~\ref{main:A} admitting no $V$ in \eqref{eq:certificate} of any degree. More generally, no effective list of semialgebraic sufficient tests for stability, with rational descriptions allowing arbitrary real quantified auxiliaries, covers all stable members.
\end{prop}
\begin{proof}
For each member of the list, eliminate the quantifiers over the real closed field and decide the result at the given rational coefficients. Dovetailing gives the forbidden enumeration if all stable members are covered. The preceding calculation gives the polynomial special case.
\end{proof}

For even vector fields the derivative in \eqref{eq:certificate} is odd and must vanish identically. The examples in fact have no positive definite homogeneous polynomial first integral of any degree. This statement concerns the selected stable examples lacking certificates, not every member of the family. It is consistent with the existence of a common semidefinite first integral of corank one.

\subsection{A canonical nonsmooth bound}

For comparison, if $F$ is complete and $\amp(F)<\infty$, set
\[
                    V_+(z)=\sup_{t\ge0}|\Phi_t^F(z)|.
\]
This function has the following immediate properties:
\begin{align*}
 |z|&\le V_+(z)\le\amp(F)|z|,\\
 V_+(r z)&=rV_+(z)\quad(r>0),\\
 V_+(\Phi_s^F(z))&\le V_+(z)\quad(s\ge0).
\end{align*}
It is lower semicontinuous as a supremum of continuous functions and continuous at zero by the bound. It is the smallest forward nonincreasing majorant of the norm, by applying any such majorant to every forward trajectory. The formula makes no claim of continuity away from zero. For rational fields its strict superlevel sets are effectively open, by the same finite-time argument as in Proposition~\ref{prop:upper}, now retaining a neighborhood of each witness. Explicitly, the Lipschitz cutoff gives the perturbation estimate $e^{LT}|z-z'|$ on the certified segment, so strict slack produces a rational ball.

For the even-degree family one can instead use the entire supremum, which is invariant under the flow and under negation. Its supremum on the unit sphere still equals $\amp(F)$ by reversal. This explains why Corollary~\ref{cor:promise} obstructs selection of \emph{any} such norm bound with computable comparison constants, independently of the analytic form of the proposed witness.

\section{Real parameters and exact stability loci}\label{sec:loci}

The affine integer parameter above is convenient for a decision problem. The same mechanism also gives a characterization over a real interval. The point is to let a resonance certify that the parameter belongs to an \emph{open} interval. A small error in an integral ratio is compatible with the uniform estimates only if the certified interval has a built-in margin.

An effectively open subset of $[0,1]$ is a union of a computably enumerable collection of rational open intervals intersected with $[0,1]$. We allow intervals extending across either endpoint. An effectively closed set is the complement of such a set. An effective $F_\sigma$ set is a union of a uniformly effectively closed sequence. A function $g\colon[0,1]\to[1,\infty]$ is lower semicomputable if $\{x:g(x)>q\}$ is effectively open uniformly for rational $q$. These definitions use the ordinary computable presentation of the compact interval \cite{weihrauch,bris}.

\begin{main}[Real parameter universality]\label{main:D}
There is a fixed pencil $U+\lambda V$, $0\le\lambda\le1$, with $U,V$ homogeneous quadratic integer fields, and a computable sequence of nondegenerate closed rational subintervals $I_e$ with increasing affine parametrizations $\lambda_e\colon[0,1]\to I_e$, having these properties.
\begin{enumerate}
\item At every parameter all trajectories are complete and have finite length on $\R$, with distinct limits for nonconstant trajectories. A common semidefinite first integral has corank one, and the equilibrium set is fixed.
\item For every lower semicomputable $g$ as above one can effectively select $e$ from an index of $g$ so that, uniformly in $x$,
\begin{equation}\label{eq:realgain}
 \amp(U+\lambda_e(x)V)\asymp
        1+\length(U+\lambda_e(x)V)\asymp g(x).
\end{equation}
The comparison constants are independent of $e$ and $g$.
\item The stability loci on these parametrized intervals are exactly the effective $F_\sigma$ subsets of $[0,1]$. Both directions are uniform in descriptions.
\end{enumerate}
A second fixed pencil preserving Euclidean norm has the same realization for one plus total length, and the same classification for finiteness of uniform length.
\end{main}

\subsection{The upper restriction}

\begin{lem}\label{lem:effectiveopen}
For any rational affine family of homogeneous polynomial fields with parameter $\lambda\in[0,1]$, amplification and maximal length are lower semicomputable in the sense of their strict superlevel sets. Stability is an effective $F_\sigma$ condition on $\lambda$.
\end{lem}
\begin{proof}
Use the finite rational witnesses of Proposition~\ref{prop:upper}. For a fixed cube and duration the speed and Lipschitz bounds for the cutoff can be taken uniformly over the unit parameter interval. A uniform bound $K$ for the coefficient of $\lambda$ on the cube bounds the change of velocity by $K|\Delta\lambda|$. Thus for equal starts the cutoff solutions differ by at most
\[
                   KT e^{LT}|\Delta\lambda|
\]
up to absolute time $T$. Enumerate rational parameter centers, witnesses and rational radii for which the certified slack in the cube and the strict inequality both exceed the perturbation cost. For a polygon with $k$ edges the length cost is at most $2k$ times the displayed bound. The enumerated neighborhoods cover every true witness parameter by taking sufficient accuracy and a close enough center. The sublevel sets at integer thresholds are consequently effectively closed, and their union for amplification is the stability locus by Lemma~\ref{lem:gain}.
\end{proof}

\subsection{A universal open family}

Enumerate programs which print pairs $(n,J)$ with $n\ge1$ integral and $J$ a rational open interval. Ignore malformed outputs. Write $O_{e,n}$ for the relatively open union for program $e$ and label $n$. For instance the uniform family $\{g>n^2\}$ occurs among them.

Take
\[
       I_e=[2^{-2e-2},2^{-2e-1}],\qquad
       \lambda_e(x)=2^{-2e-2}(1+x).
\]
They have disjoint open neighborhoods
\[
       V_e=\big(\tfrac34\,2^{-2e-2},\tfrac52\,2^{-2e-2}\big).
\]
For each printed $(n,J)$ enumerate $\lambda_e(J)\cap V_e$ into a single open set $O_n\subset\R$, using the affine extension of $\lambda_e$. Then
\begin{equation}\label{eq:combine}
                \lambda_e(x)\in O_n
                    \quad\Longleftrightarrow\quad x\in O_{e,n}.
\end{equation}
Define
\[
 K(\lambda)=1+\sup\big(\{0\}\cup\{n^2:\lambda\in O_n\}\big).
\]
This function is defined even at the accumulation point $0$ and on gaps between the intervals. Those parameters must also satisfy the trajectory assertions.

For each $n$ enumerate integer triples $(M,l,u)$ with $M\ge1$ and $l<u$ for which
\begin{equation}\label{eq:margin}
                [(l-1)/M,(u+1)/M]\subset O_n .
\end{equation}
This is enumerable by testing finite covers. Conversely each $\lambda\in O_n$ lies in some $[l/M,u/M]$ with this margin. Take $M$ sufficiently large and round to enclosing consecutive grid points, using either neighboring cell for a grid point. A fixed neighborhood of $\lambda$ in $O_n$ then contains the enlarged interval.

Use the Diophantine representation theorem for the resulting tuples $(n,M,l,u)$. Signed endpoints can be represented by differences of nonnegative variables, with equations for the differences. Denote the resulting fixed polynomial again by $P$, with $b_1$ associated to $n$ and three other entries of $b$ written $b_M,b_l,b_u$. There is no program coordinate required for this version. The integer projection of $P=0$ consists of precisely the certificates \eqref{eq:margin} with their labels.

\subsection{An oscillator for interval membership}

Replace the program oscillator in \eqref{eq:extra} by the following one. Include a frozen real scalar $w_0$ on the arithmetic sphere and set
\begin{equation}\label{eq:psi}
       \psi(w_0)=\frac{16 w_0^2}{(1+4 w_0^2)^2},\qquad
       \omega=c\big(\lambda b_M-(1-\psi)b_l-\psi b_u\big).
\end{equation}
Here $\psi=\psi(w_0)$. Its range is contained in $[0,1]$ since $(1+4w_0^2)^2-16w_0^2=(1-4w_0^2)^2$, and every value in that interval occurs for $0\le w_0\le1/2$. Use the real part of the oscillator directly. Keep the polynomial frequency $P^h(r,b)^2$, all ratio signals, and the same filter and output equations with the new polynomial degree.

\begin{lem}[Robust interval test]\label{lem:margin}
The modified arithmetic sphere satisfies Theorem~\ref{thm:sphere} with $H(a)$ replaced by $K(\lambda)$ and with lower bounds for every $n$ with $\lambda\in O_n$. Its skew entries after clearing and homogenization are affine in $\lambda$ and uniformly bounded in coefficients on $[0,1]$.
\end{lem}
\begin{proof}
The primitive estimate and the integration by parts estimate did not use the origin of a direct frequency. They apply with separation $|\omega|$. If any separation exceeds or equals $\eta|c||r|^L$, use the first case of Proposition~\ref{prop:round}. As before $cr=0$ gives zero observation. Otherwise, in the remaining case, rounding gives $|b_j-r k_j|\le\eta |r|^L$ and $P(k)=0$. Here the fixed rounding constant uses only this new polynomial. Write $M,l,u$ for the recovered certificate and $n=k_1$. Since $|\lambda|\le1$ and the endpoint combination is convex, division by $|cr|$ in the direct test gives
\[
       |\lambda M-(1-\psi)l-\psi u|
                     \le 3\eta |r|^{L-1}<1
\]
for $\eta<1/3$. In particular $\lambda$ lies in the enlarged interval of \eqref{eq:margin}, so $\lambda\in O_n$. No bound on the magnitudes of the three certificate entries is needed. Formula \eqref{eq:balance} now gives the upper estimate. The same formula gives individual finiteness for all trajectories.

Conversely, for any $\lambda\in O_n$ choose a certificate whose inner interval contains $\lambda$. Take $w_0$ with
\[
               \psi(w_0)=(\lambda M-l)/(u-l).
\]
With $b=rk$ for an exact witness all direct frequencies vanish. The new coordinate uses at most $1/4$ of the squared sphere budget. The positive amplitudes in Section~\ref{sec:lower} can still be chosen once and for all with total squared norm less than $1/2$, taking $r$ small enough for the remaining frozen entries. The proof of positive mean and convergence is unchanged. It gives the finite forward lower bound independent of $\lambda$ and the certificate.

For polynomial data multiply both field and observation by the earlier clearing square times $(1+4w_0^2)^2$. This is positive, bounded above and below on the sphere and independent of $\lambda$. The function $\psi$ is even, so the parity check for the skew entries remains valid. Homogenize to a common even degree. The only occurrence of the parameter is affine, and all coefficients are bounded on the parameter interval.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:D}]
Use Lemma~\ref{lem:margin} directly in the finite clock construction without the normalization \eqref{eq:normalized}. Bounded coefficients already give the uniform speed bound. Apply Theorem~\ref{thm:transfer} and clear constant rational denominators. We obtain \eqref{eq:realgain} first with $K(\lambda)$ on the full interval. By \eqref{eq:combine} and the square comparison in Theorem~\ref{main:C}, this gives the asserted realization. All trajectory and stationarity statements follow as in Theorems~\ref{main:A} and~\ref{main:B}.

For the locus assertion let $E=\bigcup_{k\ge1} C_k$ with $C_k$ uniformly effectively closed. Replace $C_k$ by the union of the first $k$ sets so that they increase. Print open sets $O_{e,k}=[0,1]\setminus C_k$ in relative notation. A parameter outside $E$ lies in every one of these sets, while a parameter in $E$ lies in only finitely many. Thus $K(\lambda_e(x))$ is finite exactly on $E$. The converse follows from Lemma~\ref{lem:effectiveopen}. The argument for the norm-preserving pencil uses the same open family and the second version of the clock.
\end{proof}

\begin{ex}
One rational subinterval has stable parameter set precisely its rational points. Indeed rational points in $[0,1]$ are a computable union of singleton closed sets and the affine changes are rational. Thus a pencil can be stable at all rational parameters of the interval and unstable at every irrational one, even though every trajectory for every parameter has two limits. In this example no uniform stability radius can work over the rational points. Such a radius would give a common finite amplification bound on a dense set, which extends to the interval by lower semicontinuity.
\end{ex}

\begin{ex}
The realization also separates boundedness of amplification at each parameter from boundedness over a compact parameter set, even when all parameters are stable. Take $g(0)=1$ and $g(x)=1/x$ on $0<x\le1$. For $q\ge1$ its strict superlevel set is the relatively open interval $(0,1/q)$, and for $q<1$ it is the whole interval. Hence $g$ is lower semicomputable. Its realization is stable everywhere on the selected subinterval, yet no single radius works at tolerance one there.
\end{ex}

\section{Stability over parameter intervals}\label{sec:interval}

The real parameter theorem has a consequence at a different level of definability. In this section the vector fields $U,V$ are held fixed. The only input is a closed nondegenerate interval $I\subseteq[0,1]$ with rational endpoints. Write
\[
                  A(\lambda)=\amp(U+\lambda V).
\]
We compare five questions about the same function. The statements hold also with $A$ replaced by one plus the maximal length in the norm-preserving version.

\begin{thm}\label{thm:interval}
The following completeness assertions hold for these interval inputs.
\begin{center}
\begin{tabular}{@{}p{.71\linewidth}l@{}}
\toprule
Property on $I$ & Complexity\\
\midrule
$A$ is finite somewhere & $\Sigma^0_2$-complete\\
$A$ is finite on a set of positive measure & $\Sigma^0_2$-complete\\
$A$ is bounded by a common finite constant & $\Sigma^0_2$-complete\\
$A$ is finite at every rational point & $\Pi^0_3$-complete\\
$A$ is finite at every point & $\Pi^1_1$-complete\\
\bottomrule
\end{tabular}
\end{center}
The last assertion still has hardness on instances where every rational point passes the individual test.
\end{thm}

Here $\Pi^0_3$ denotes predicates with a universal, existential and universal number block and recursive matrix. The lightface class $\Pi^1_1$ is given by universal quantification over functions $\N\to\N$ followed by an arithmetical predicate. Equivalently one may quantify over reals coded by sequences. We use the standard effective tree normal form \cite{sacks,moschovakis}. The distinction between the superscripts $0$ and $1$ in the last two entries of the table is essential.

\subsection{Upper bounds}

Write $E_k=I\cap\{A\le k\}$ for positive integers $k$. These are uniformly effectively closed in a computably compact interval by Lemma~\ref{lem:effectiveopen}. Emptiness is semidecidable by searching for a finite subcover of $I$ by the enumerated complementary intervals. Hence existence of a point with finite $A$ is $\Sigma^0_2$.

For positive Lebesgue measure, denoted by $|\cdot|$ in this paragraph, note that $\big|\bigcup_k E_k\big|>0$ exactly when some $E_k$ has measure at least $1/j$ for some positive integer $j$. This follows from countable subadditivity in the nontrivial direction. The complement of $|E_k|\ge1/j$ is enumerable by increasing finite unions of the open intervals in the complement, since the lengths of finite unions with rational endpoints are computable. Again the result is $\Sigma^0_2$.

Uniform boundedness is existence of $k$ for which the relatively open set $I\cap\{A>k\}$ is empty. Nonemptiness of this open set is enumerable. For all rational points to pass the individual test is a universal number quantifier in front of a uniform $\Sigma^0_2$ test. Finally the predicate $A(\lambda)<\infty$ is arithmetical in a name of $\lambda$ since membership in enumerated open intervals is semidecidable relative to a fast Cauchy name. Quantifying over all such names gives the last upper bound.

\subsection{Number quantifiers}

For hardness in the first three rows, use a program which prints the entire interval for label $n$ if $n\in W_a$ and nothing otherwise. On the corresponding subinterval the function $K$ in Section~\ref{sec:loci} is constant, with value $H(a)$. Thus all three tests hold precisely when $W_a$ is finite. The reduction uses a computable choice of program and hence of rational endpoints.

For the rational-point question take a predicate
\[
               \forall j\ \exists k\ \forall l\ R(i,j,k,l)
\]
with a recursive matrix. Enumerate the rationals of $[0,1]$ without repetition as $r_j$. Use the effective $F_\sigma$ set consisting of exactly those $r_j$ for which $\exists k\,\forall l\,R(i,j,k,l)$. To obtain the closed presentation, for each $(j,k)$ start with the singleton $r_j$ and enumerate its full complement. If a failing $l$ is ever found, enumerate the whole interval as complement instead. This gives the required uniformly effectively closed pieces. Rational points correspond in both directions under $\lambda_e$, proving $\Pi^0_3$-hardness.

\subsection{A real quantifier invisible at rational inputs}

For the final lower bound we use that well-foundedness of recursive trees on $\N^{<\N}$ is $\Pi^1_1$-complete. More precisely one may take a uniformly recursive family with this complete index set, by the normal form cited above. A tree is closed under taking initial segments. A branch is an infinite sequence all of whose finite initial segments belong to the tree.

We need an effectively closed Cantor set $C\subset(0,1)$ with no rational point. Here is an explicit construction. Start with a nondegenerate closed rational interval in $(0,1)$. At stage $j$ put two disjoint closed rational subintervals strictly inside each current interval, each of positive length at most $2^{-j-2}$, both missing $r_j$. Such choices can be made by rational search. Take the intersection of the successive finite unions. Each binary sequence gives one point by nested intervals and shrinking diameters. Different sequences separate at their first differing choice. At each fixed depth the intervals are separated by positive rational gaps, so each cylinder can be read as a rational open interval relative to $C$. No $r_j$ belongs to $C$.

Given a recursive tree $\mathcal T$, encode a branch $(n_0,n_1,\dots)$ by the binary string
\[
                    0^{n_0}1\,0^{n_1}1\,0^{n_2}1\cdots .
\]
Define $D_{\mathcal T}\subseteq C$ by requiring for each $j\ge1$ a prefix consisting of $j$ completed blocks whose associated tuple belongs to $\mathcal T$. For each $j$ this is the union of effectively listable cylinders relative to $C$. The closed requirement of membership in $C$ is itself an effective countable intersection of open sets, by taking shrinking neighborhoods of the finite unions in the construction. Thus $D_{\mathcal T}$ is an effective $G_\delta$ uniformly in the tree. Requiring arbitrarily many completed blocks excludes a tail of zeros. It follows that
\[
               D_{\mathcal T}\ne\varnothing
              \quad\Longleftrightarrow\quad
               \mathcal T\text{ has a branch}.
\]
Use Theorem~\ref{main:D} for the complement of $D_{\mathcal T}$, an effective $F_\sigma$ containing every rational point. Every parameter of the selected interval passes the finiteness test precisely for a well-founded tree. This proves the last row of Theorem~\ref{thm:interval}, including the additional restriction.

\begin{cor}
For one fixed quadratic integer pencil it is $\Sigma^1_1$-complete, given rational endpoints, to decide whether there is any unstable parameter between them. Hardness persists when rational endpoints and all intermediate rational parameters are stable, every trajectory for every real parameter is rectifiable, and the equilibrium set is fixed.
\end{cor}
\begin{proof}
Complement the final test and its reductions. Under the stated promise the endpoints cannot be witnesses.
\end{proof}

This corollary concerns uncertainty in a coefficient. The initial equilibrium in the decision problem is always the origin. In contrast, asking whether some point of a prescribed set is an equilibrium with a given stability property would place the real quantifier on the state space. No exchange of these two quantifiers was used.

\section{Further consequences for length}\label{sec:more}

\subsection{Restriction to invariant families of Euler velocities}

An application of the norm-preserving pencil can be phrased without any parameterization of a fluid outside a finite-dimensional family. Tao's embedding theorem \cite[Theorem 1.1]{tao} applies to a finite-dimensional quadratic system $\dot z=B(z,z)$ whose symmetric bilinear polarization satisfies $\langle B(z,z),z\rangle=0$ for a positive definite inner product. It gives a linear injection into smooth divergence-free velocities on a compact Riemannian manifold intertwining the evolution with the incompressible Euler equation. See also \cite{torres} for other finite-dimensional Euler families.

\begin{cor}\label{cor:euler}
For each $a$ there is a compact Riemannian manifold and a finite-dimensional invariant linear family of Euler velocities, with the same family dimension for all $a$, having the following properties.
\begin{enumerate}
\item Every velocity trajectory in the family is complete and rectifiable, and each nonconstant one has distinct steady limits.
\item The supremum of lengths over starts of norm one in the family is finite exactly for $a\in\fin$. This equivalence holds for any norm on that finite-dimensional family.
\end{enumerate}
\end{cor}
\begin{proof}
Polarize $F_a^*$ by
\[
 B(z,w)=\tfrac12(F_a^*(z+w)-F_a^*(z)-F_a^*(w)).
\]
It satisfies the required cancellation by Theorem~\ref{main:B}. Apply the embedding theorem and transport the Euclidean norm by the linear injection. The claims are immediate in this norm. For any other norm $\|\cdot\|_*$ on the family choose $0<c\le C$ with $c|z|\le\|z\|_*\le C|z|$ in the transported coordinates. Lengths on the same curves change by factors between $c$ and $C$ by the polygonal definition. Normalization of initial points costs at most another factor of $\max(C,1/c)$ by homogeneity. Finiteness and failure of a common bound are preserved.
\end{proof}

This is a statement relative to the family. The manifold and the injection may depend on $a$. We require neither an effective encoding of arbitrary Riemannian manifolds nor an algorithmic assertion about the full Euler equation. Perturbations outside the indicated space are not being tested.

\subsection{Endpoint distances and lengths}

The following comparison separates two ways to measure a trajectory. For nonconstant rectifiable trajectories let
\[
        \mathcal R(F)=\sup_{z:\ F(z)\ne0}
        \frac{\int_{\R}|F(\Phi_t^F(z))|\,dt}
        {|\Phi^F_{+\infty}(z)-\Phi^F_{-\infty}(z)|}
\]
whenever the endpoints exist and differ. Theorem~\ref{main:B} immediately gives large lower bounds for this ratio, since endpoint distance is at most twice the initial norm. In fact the construction already contains a stronger obstruction on one fixed sphere.

\begin{prop}\label{prop:ratio}
There exists a fixed positive integer $n_0$ such that whenever $W_a$ contains an integer at least $n_0$, the norm-preserving lift in Theorem~\ref{main:B} has $\mathcal R(F_a^*)=\infty$. This includes inputs for which the uniform length bound is finite.
\end{prop}
\begin{proof}
Choose $n_0$ with $c_* n_0^2>2\pi$. For such an output the original normalized arithmetic sphere admits a finite trajectory segment $[0,T]$ on which the nonnegative observation has integral exactly $2\pi$, by continuity of the integral and the lower bound. Use this fixed segment in the second finite clock construction.

Set $t=R>0$, take the extra pair of radius $1/4$, and let the clock pair $(p,z)$ have radius $RT$. At physical time zero take $p=0$, $z=RT$ and the simulated vector equal to $R$ times the original direction at time $T/2$. Use the remaining norm for $b>0$. These choices are possible for all sufficiently small $R$. The clock relation \eqref{eq:angleclock} becomes $d\theta=dp/(2R)$, so its entire open time range in the old coordinates is exactly $(0,T)$ after the indicated shift. The extra pair makes precisely one full turn and has equal limiting positions. It contributes $\pi/2$ to length. The endpoints of the whole sphere curve are at distance at most $2R+2RT$, accounting for $y$ and $p$, and differ because $p$ changes.

On the exact copy \eqref{eq:copy}, projection onto $x$ retains a factor $r_0$ of the length. The copy map on the sphere is Lipschitz since the difference of the two $j$th powers has norm at most $j$ times the difference of the unit vectors by telescoping. Thus the endpoint distance in the lifted space tends to zero with $R$, while length stays bounded below. Constant positive time changes do not affect the quotient. Finally the enumeration contains programs printing a singleton as large as desired.
\end{proof}

The ratio in Proposition~\ref{prop:ratio} has a different denominator from the uniform length test. Even for one fixed algebraic vector field with no nonconstant orbit returning to its initial point, the quotient by endpoint distance can lose all control of length.

\section{Scope of the conclusions}

Three restrictions on the conclusions are worth spelling out. First, the integer input controls the coefficients. Even in the undecidable families the question at the origin for a \emph{single} fixed input has a definite truth value. The real interval theorem changes the decision problem by quantifying over parameters. Its hardness is compatible with a much lower complexity for each rational specialization.

Second, the unbounded quantity at an unstable input is a supremum over initial states. No single solution of the constructed field tends to infinity. Even with the common equilibrium set known, a bound on endpoint distances would ignore motion along the interior of an orbit. The second pencil preserves the entire norm and still has no algorithm for determining whether the lengths admit a common bound.

Third, the passage to degree two uses many coordinates. In the arithmetic sphere one pair is needed for each tested signal and each filter. The quadratic transfer then uses full tensor powers of the sphere space. Reducing the number of variables in the arithmetic representation would help, but a substantially smaller quadratic lift could be equally important. It would have to preserve integrated observations on the exact copy and give adequate control of excursions of nearby points in both time directions. A lift that is accurate only for a fixed finite duration would not by itself supply the needed uniform estimates.

\section*{AI disclosure}
The mathematical development and writing of this manuscript were primarily AI-generated with OpenAI Codex. AI assistance included proof construction, literature searches, drafting and review. The arguments are presented as written proofs. No formal verification or independent peer review is claimed.

\end{document}